\documentclass{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}{Conjecture}
\theoremstyle{definition}
\newtheorem{example}{Example}

\DeclareMathOperator{\tr}{Tr}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ran}{ran}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Lset}{\mathcal L}
\newcommand{\ph}{\Phi_A}

\newcommand{\eps}{\varepsilon}
\newcommand{\HS}[1]{\lVert #1\rVert_2}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\diag}{\operatorname{diag}}
\title{When Do Sharp Scalar Constants Lift to Determinantal Power Sums?}
\author{Zixuan Ye}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We compare the best ratio of two nonnegative linear combinations of power sums on a simplex with the best normalized determinant ratio on matrix partitions of the identity. In degree three we give an exact test using $m$ scalar values, two additional evaluations and a double-root condition. In degree four with at least four summands, and in degree five with three summands, the lifting set is already nonsemialgebraic inside the strictly positive coefficient region. In these ranges every integer greater than one occurs as the least dimension of a counterexample. We prove these assertions by relating determinant loss to the distance from a scalar sum of projections and, for three summands, by a reflection on two positive spectral values. For quartic numerators over the second power sum we obtain an explicit classification for every number of summands. The only case left open by our semialgebraicity results is the ternary quartic. We give a complete test on its degree-cancellation locus and a finite test for a class of directions required to lift for every common weight. We also reduce eventual lifting under a common scalar shift to four univariate trace minima. The finite trace certificates used in the proofs are supplied separately.
\end{abstract}
\tableofcontents{}
\section{Introduction}
\subsection{The problem and the degree boundary}
For $m,R\ge1$ take positive definite Hermitian $n$-by-$n$ matrices $A_i$ with $\sum_{i=1}^m A_i=I$. Put $M_j=\sum_i A_i^j$ for $j\ge1$ and write
\[
 P_\alpha=\alpha_0 I+\sum_{j=1}^R\alpha_j M_j,\qquad
 Q_\beta=\beta_0 I+\sum_{j=1}^R\beta_j M_j.
\]
The vectors $\alpha,\beta\in\R_{\ge0}^{R+1}$ are arbitrary with $\beta\ne0$. Define
\[
 C_m=\inf_{n\ge1,A}\left(\frac{\det P_\alpha}{\det Q_\beta}\right)^{1/n},
 \qquad c_m=\inf_{A,\ n=1}\frac{P_\alpha}{Q_\beta},\qquad
 \Lset_{m,R}=\{(\alpha,\beta): C_m=c_m\}.
\]
We suppress the arguments of the constants. A pair in this set \emph{lifts}. Commuting tuples cannot lower the scalar constant, by simultaneous diagonalization. How much more is required to cover all tuples?

The polynomial coordinates used throughout are
\[
 a(z)=\alpha_0+\alpha_1+\sum_{j=2}^R\alpha_j z^{j-1},\qquad
 b(z)=\beta_0+\beta_1+\sum_{j=2}^R\beta_j z^{j-1},\qquad
 \ph(f)=\sum_i A_i f(A_i).
\]
Thus $P_\alpha=\ph(a)$, $Q_\beta=\ph(b)$ and $\ph(1)=I$. The one-degree shift matters when interpreting the results.

\begin{theorem}[Cubic test]\label{cubic}
All pairs lift for $m\le2$ or $R\le2$. For $m\ge3$ and $R=3$ set
\[
 k=m-1,\quad r=\frac{k}{m},\quad s=\frac{k}{k^2-1},\qquad
 \gamma=\min_{1\le j\le m}\frac{a(1/j)}{b(1/j)},\quad h=a-\gamma b .
\]
Then $c_m=\gamma$. Lifting is equivalent to
\begin{equation}\label{test}
 h(r),h(s)\ge0,\qquad
 h(1/j)=0\ \Longrightarrow\ h'(1/j)=0\quad(2\le j\le m-2).
\end{equation}
\end{theorem}
This takes $O(m)$ real arithmetic operations and comparisons. It gives a semialgebraic set, that is, a finite Boolean combination of polynomial equalities and inequalities. The derivative test comes from an infinite family of matrix tests. Its reduction to a single derivative uses the degree bound in an essential way.

\begin{theorem}[Higher degrees]\label{high}
If $m\ge4,\ R\ge4$, or $m=3,\ R\ge5$, the strictly positive part of $\Lset_{m,R}$ is nonsemialgebraic. Indeed a polynomial curve of degree at most six in the first case and at most four in the second meets it in infinitely many components. In either range, for every $q\ge2$ there is a strictly positive pair for which $\det P_\alpha\ge c_m^n\det Q_\beta$ first fails in dimension $q$.
\end{theorem}

\begin{conjecture}\label{conj}
The set $\Lset_{3,4}$ is semialgebraic.
\end{conjecture}
An explicit exception to the high-degree complexity is the entire quartic slice $Q=dM_2$. Theorem~\ref{face} describes it by two half-planes and finitely many line segments after normalization. Its proof uses the cubic result at two of the intercepts.

For the remaining case set $U=1/3,\ B=1/2,\ T=2/3,\ V=1$. On the locus $\alpha_4=c_3\beta_4$, lifting is equivalent to $(a-c_3b)(T)\ge0$. We also study the stronger requirement that a fixed scalar-sharp difference lift for every common weight. For negative leading coefficient we reduce this requirement to four evaluations and a two-variable polynomial inequality on a compact triangle (Theorem~\ref{negative}). Even testing every tuple of individually weighted projections in matrix order misses some quartic failures. These facts explain both the appeal and the limitation of the projection approach. For a prescribed numerator $aI+bM_2+cM_3+dM_4$ and a nonpositive leading difference, the single extra test at $T$ suffices if $d\le6a+2b$ (Theorem~\ref{restricted}). For either sign, Theorems~\ref{traces} and~\ref{shift} characterize eventual lifting after adding $sI$ to both scalar-normalized sides. The trace minimum is attained in dimension at most two. Theorem~\ref{rho} identifies an algebraic threshold where one planar family ceases to detect all ordinary trace failures.

Section~\ref{count} gives a countable polynomial characterization in every degree.

\subsection{Ideas and related work}
The classical starting point for Example~\ref{toy} is the three-matrix question posted by math110~\cite{math110},
\[
 \det(I+6M_3)\ge5^n\det M_2 .
\]
The scalar case is Schur's inequality under the sum constraint. In a solution of this problem, cubesteak~\cite{cube} bounds an inverse trace by introducing an auxiliary Hermitian variable and giving a trace sum of squares. This device motivates the polynomial $Q_x(X)$ of Section~\ref{finite}. The new issue for the cubic classification is to handle every shift of the inverse, including the two gaps for which the relevant equality blocks have different supports. Example~\ref{toy} gives the entire parameter set and recovers the displayed inequality at $t=6$ with sharp constant $5$.

Scalar sums of projections were classified by Kruglyak, Rabanovich and Samoilenko~\cite{KRS}. The finite-dimensional problem is closely related to tight fusion frames, for example the equal-rank construction problem in~\cite{frames}. Related uses of projection sums in the study of non-closure of quantum correlation sets appear in Dykema, Paulsen and Prakash~\cite{DPP}. Our obstruction concerns polynomial descriptions of a set of inequalities, so we require both witnesses and estimates on the intervening intervals. We use the two elementary reflections from this theory, with proofs and dimension counts below. Exact scalar sums give obstructions immediately. The converse question requires a stability estimate. In Section~\ref{four} we remove almost scalar equality blocks before rounding the remaining spectrum. This gives a bound relative to the mass on which a perturbation actually acts. In Section~\ref{five} we instead transport two spectral values through a kernel construction.

In the cubic problem the positive result needs control of a \emph{weighted} trace. We clip an inverse at one end of the spectrum and use a convex function of a rounded projection sum at the other. Small exceptional cases use cyclic polynomial identities, in the spirit of the tracial sums of squares of Klep and Schweighofer~\cite{KS}. Our applications use only the direct implication from such identities to trace positivity. At the ternary quartic boundary, moving equality configurations force a changing kernel in the Gram matrices. We give details of how to certify the resulting continuum of identities. We use real quantifier elimination in the form of the projection theorem for semialgebraic sets~\cite{BCR}.

\section{Preliminaries and the cubic reduction}
We allow $A_i\succeq0$. Indeed, scalar Jensen applied in the spectral measure of each $A_i$ at a unit vector $w$ gives
\[
 1\ge \langle M_j w,w\rangle\ge \sum_i\langle A_i w,w\rangle^j\ge m^{1-j}.
\]
Thus every nonzero coefficient vector gives a uniformly positive matrix. Replacing $A_i$ by $(1-t)A_i+tI/m$ and letting $t\downarrow0$ preserves the infima and recovers strict violations on the open domain. The scalar minimum is attained on the closed simplex. When $\alpha=0$ lifting is automatic. All logarithms below assume nonzero vectors. We use the unnormalized trace and the Hilbert--Schmidt norm $\HS{X}^2=\tr X^*X$. For $P,N\succ0$,
\begin{equation}\label{log}
 \log\det P-\log\det N\ge\tr P^{-1}(P-N),\qquad
 \frac{d}{dt}\tr (P+tD)^{-1}D=-\tr\big((P+tD)^{-1/2}D(P+tD)^{-1/2}\big)^2
\end{equation}
on the positive interval for $D=D^*$. The first follows from $\log y\le y-1$ on the spectrum of $P^{-1/2}NP^{-1/2}$.

\subsection{Scalar supports and projections}
For $m\le2$ the matrices commute. For $R\le2$ both polynomials are affine in $S=M_2$, whose spectral endpoints $1/m,1$ are attained by scalar tuples. This proves the first assertion of Theorem~\ref{cubic}. Write $H=M_3$. Two useful identities are
\begin{align}
 H-S^2&=\sum_i(A_i-S)A_i(A_i-S)\succeq0,\label{var}\\
 (m+1)S-mH-I&=\sum_\ell\sum_{i<j,\ i,j\ne\ell}(A_i-A_j)A_\ell(A_i-A_j)\succeq0.\label{chord}
\end{align}
For the latter, the inner sum is $(m-1)\sum_{i\ne\ell}A_iA_\ell A_i-(I-A_\ell)A_\ell(I-A_\ell)$.

Write $h=d_0+d_1z+d_2z^2$ as in Theorem~\ref{cubic}. If $d_2\le0$, \eqref{chord} bounds $\ph(h)$ below by the chord of $h$ through $1/m,1$ evaluated at $S$, hence by zero. In this case \eqref{test} also follows from concavity. For $d_2>0$ minimize $\sum_i x_i h(x_i)$ on the simplex. On the positive support, $d_0+2d_1x_i+3d_2x_i^2$ is constant. If two values $u<v$ occur, the second derivatives at them are $-3d_2(v-u),3d_2(v-u)$. Two small entries give a negative variation by transfer between them. One small entry and $\ell\ge2$ large ones give a negative variation with velocities $1,-1/\ell,\ldots,-1/\ell$. On a two-point support, $u+v=1$ and $2d_1+3d_2=0$ make the objective constant on the edge. A uniform support therefore attains the minimum, which is zero by construction. This proves $c_m=\gamma$.

Let $\Lambda_m$ consist of scalar sums $\sum_i\Pi_i=\sigma I$ of $m$ orthogonal projections (each self-adjoint, with no pairwise orthogonality required) in any positive finite dimension. There are no such sums in $(0,1)$. Taking complements gives $\sigma\mapsto m-\sigma$. For $\sigma>1$ let $J:\bigoplus_i\ran\Pi_i\to\C^n$ sum the inclusions and $D_i$ be the coordinate projections. Since $JJ^*=\sigma I$, the projection $W=I-J^*J/\sigma$ has rank $(\sigma-1)n$ and $D_iWD_i=(1-1/\sigma)D_i$. The compressions $WD_iW/(1-1/\sigma)$ on $\ran W$ are projections summing to $\sigma/(\sigma-1)$ times the identity. Both transformations are involutions. In particular
\begin{equation}\label{gap}
 \Lambda_m\cap(1,m/(m-1))=\varnothing.
\end{equation}

For $\sigma>0$ the tuple $\Pi_i/\sigma$ tests $h(1/\sigma)\ge0$. Applying the kernel reflection to $m$ and then taking complements yields $1/r,1/s$. With four projections, iteration of $x\mapsto4-x/(x-1)$ from $3$ yields $2+1/\ell$, $\ell\ge1$. Complements give $2-1/\ell$. Adjoining $j-2$ identities and $m-j-2$ zeros proves the two-sided derivative condition in \eqref{test}.

\subsection{Reduction to three inverse traces}
\begin{lemma}\label{gaps}
For $m\ge3$, every $x\ge0$ and each of the three pairs
\[
 (u,v)=(r,1),\quad (1/k,s),\quad (1/m,1/k)
\]
one has $\tr(xI+H)^{-1}D_{u,v}\ge0$, where $D_{u,v}=H-(u+v)S+uvI$.
\end{lemma}
We prove the lemma in Sections~\ref{large}--\ref{finite}. First we finish the reduction. Suppose $d_2>0$ and \eqref{test} holds. If a central node is a zero, $h$ is a positive multiple of a square. Otherwise write $h/d_2=(z-1/j)(z-y)$ at a minimizing support size $j\in\{1,k,m\}$. For $j=1$ we have $y\ge r$, giving $D_{r,1}+(y-r)(I-S)$. For $j=m$ we have $y\le1/k$, giving $D_{1/m,1/k}+(1/k-y)(S-I/m)$. For $j=k$ we have $1/m\le y\le s$, giving a convex combination of the two smaller-root pairs. Thus the lemma holds with $D=\ph(h)$ in place of $D_{u,v}$.

If $j=m$ and $y\le0$, \eqref{var} gives $D/d_2=H-S/m-y(S-I/m)\succeq0$. Otherwise $d_0\ge0,d_1<0$. Move along $P_\alpha+tD$ to $t=\alpha_2/(-d_1)$. All coefficients remain nonnegative and the cubic one stays positive. At the endpoint the inverse trace is nonnegative by the lemma after rescaling. Both parts of \eqref{log} now give $\log\det P_\alpha\ge\log\det(\gamma Q_\beta)$. This proves Theorem~\ref{cubic} subject to the lemma.

\subsection{Three examples}
In each example $t\ge0$ and $E_m$ denotes the set of lifting parameters. For $m\le2$ it is always $[0,\infty)$. In the formulas below $m\ge3$. Write $f=a/b$. At a winning node $y=1/j$, the sign of $h(x)$ is the sign of $f(x)-f(y)$. We give the calculations to exhibit the mechanisms behind isolated points.

\begin{example}[A cubic over a quadratic]\label{toy}
For $P=I+tM_3,\ Q=M_2$ one has $c_m=\min_j(j+t/j)$ and
\[
 E_m=[0,m/(m-1)]\ \cup\ \{j^2:2\le j\le m-2\}\ \cup\ [(m-1)^2-1,\infty).
\]
Indeed adjacent winning indices switch at $j(j+1)$, and $f(x)-f(y)=(x-y)(t-1/(xy))$. Index $1$ requires $t\le1/r$, each central index requires $t=j^2$, index $k$ requires $t\ge k/s$, and index $m$ always passes while winning. At a double root the remaining tests hold automatically.
\end{example}
\begin{example}[A common parameter in both polynomials]
Let $P=I+tM_3,\ Q=I+tM_2$. Then $c_m=\min_j(j^2+t)/(j^2+jt)$. For $m=3$ all $t$ lift. For $m\ge4$,
\[
 E_m=\{j(j-2):2\le j\le m-2\}\ \cup\
 [k^2-2k-1+1/k,\infty).
\]
For $t>0$ the difference has the sign of $(x-y)(x+y+txy-1)$. The switches from $j$ to $j+1$ occur at $j^2-j-1$, in increasing order, so index $1$ never wins. The central stationary values are $j(j-2)$. At $1/k$ the test at $s$ reads $t\ge(k-1)/s-k$, the stronger of the two. At $1/m$ both tests follow from the comparison with $1/k$. The value $t=0$ is immediate. In particular the intersection over all $m$ is the infinite discrete set $\{j(j-2):j\ge2\}$.
\end{example}
\begin{example}[A moving cubic denominator]
For $P=I+9M_3,\ Q=M_2+tM_3$ one has $c_m=\min_j(j^2+9)/(j+t)$ and
\[
 E_m=\begin{cases}
 [0,12/7]\cup[3,\infty),&m=3,\\
 [0,3/17]\cup\{5/4\}\cup[23/7,\infty),&m=4,\\
 \{0,5/4\}\cup[(8m-9)/(2m-1),\infty),&m\ge5 .
 \end{cases}
\]
The function $(j^2+9)/(j+t)$ increases for real $j\ge3$ (strictly beyond $3$). The winners are $3,2,1$ in order with switches at $3/5,7/3$. The difference has the sign of $(x-y)(9xy-1-t(x+y))$. For $y=1/3,1/2$ a central win requires $t=0,5/4$ respectively. A win at $1/k$ requires $t\le(9s/k-1)/(s+1/k)$ since $(9xy-1)/(x+y)$ increases in $x$. At $1/m$ the comparison with $1/k$ suffices. Finally $y=1$ requires $t\ge(9r-1)/(1+r)$.
\end{example}
\section{The gap next to one}\label{large}
Here $q=1/m$, $r=1-q$, $g=1+r$, $D=H-gS+rI$, $d=\tr D$ and $p(t)=(t-1)(t-r)$. The difficulty is that the trace of $D$ and the trace against an inverse need not have the same sign for a general Hermitian matrix. We control the price of the change of weight by the defect $d$ itself.

\subsection{Two defect estimates}
Put $\mathcal E(X)=\sum_i\sqrt{A_i}X\sqrt{A_i}$. We claim
\begin{equation}\label{E}
 D\succeq r(\mathcal E(S)-S),\qquad d\ge0.
\end{equation}
For $k$ positive semidefinite matrices $B_j$ summing to $D_0\preceq I$ put $L_j=D_0^{-1/2}B_jD_0^{-1/2}$ on its support. There $\sum L_j^2\preceq I$ and $\sum L_j(I-D_0)L_j\succeq(I-D_0)/k$ by completing squares about $I/k$. Subtracting and taking a congruence gives $\sum B_j^2\preceq D_0-D_0(I-D_0)/k$, also valid on the kernel. Omitting $A_i$ gives $S\preceq I-(A_i-A_i^2)/r$. Conjugate by $\sqrt{A_i}$ and sum. This gives \eqref{E} since $\mathcal E$ preserves trace.

Set $\ell=\sum_i\tr A_i(I-A_i)(A_i-rI)^2$, $v=\tr(H-S^2)$. Expanding squared norms and cycling factors gives
\begin{align*}
 J(z)&=\sum_{i\ne j}\HS{\sqrt{A_i}(A_i+A_j-zI)\sqrt{A_j}}^2\\
 &=\tr\big[2H+2S^2-4M_4-4z(S-H)+z^2(I-S)\big].
\end{align*}
In particular $\ell-v/2=J(2r)/4\ge0$. Apply Cauchy--Schwarz to the $k-1$ terms $\sqrt{A_i}A_p\sqrt{A_j}$ with $p\ne i,j$. Then
\[
 J(1)\le(k-1)\left[\tr(S-2H+M_4)-\sum_p\sum_{i\ne p}\tr A_iA_pA_iA_p\right].
\]
For fixed $p$ the inner sum is at least $\tr A_p^2(I-A_p)^2/k$ by the same inequality for $\sqrt{A_p}A_i\sqrt{A_p}$. Thus $W=(k-1)^2\tr(S-2H+M_4)/k-J(1)\ge0$. Substitution with $\theta=(k-1)/(k+1)$ gives
\[
 W+\frac{(k+1)^2}{k}(\ell-v/2)=(k-1/k)(d-\theta v/2).
\]
Consequently $v/2\le d/\theta$ and $\ell\le\theta d+(1-\theta^2)v/2\le3d$.

On Hermitian matrices use the positive semidefinite real form
\[
 \mathcal B(X,Y)=\tr X(Y-\mathcal E(Y))
 =\tfrac12\sum_i\tr [X,\sqrt{A_i}]^*[Y,\sqrt{A_i}].
\]
Write $\mathcal B(X)=\mathcal B(X,X)$. Since $\tr X\sqrt{A_i}X\sqrt{A_i}=\tr(A_i^{1/4}XA_i^{1/4})^2\ge0$, we have $\mathcal B(D)\le\tr D^2$. Replacing $D$ in each commutator by $D-p(A_i)$ gives a second bound
\[
 \mathcal B(D)\le\sum_i\tr A_i(D-p(A_i))^2
 =\sum_i\tr A_i p(A_i)^2-\tr D^2\le\ell-\tr D^2.
\]
Averaging gives $\mathcal B(D)\le3d/2$.

\subsection{Clipping the inverse}
Put $Z=z(H)$ where $z(t)=1/(x+\max(t,r^2))$. On a unit eigenvector of $H$ with eigenvalue $t\le r^2$ the diagonal of $D$ is at least $t-g\sqrt t+r\ge0$ by \eqref{var}. Hence
\[
 \tr(xI+H)^{-1}D\ge\tr ZD\ge d/(1+x)-r\mathcal B(Z,S)
\]
by applying \eqref{E} against $Z-I/(1+x)$. The decreasing function $z$ has Lipschitz constant $(x+r^2)^{-2}$. Thus $-(z(t)-z(u))(t-u)\ge(x+r^2)^2(z(t)-z(u))^2$. Summing in an eigenbasis of $H$ against the squared entries of $\sqrt{A_i}$ gives $-\mathcal B(Z,H)\ge(x+r^2)^2\mathcal B(Z)$. Since $gS=H+rI-D$, Cauchy--Schwarz gives
\[
 \tr ZD\ge\frac d{1+x}+\frac r g\left((x+r^2)^2\mathcal B(Z)-\sqrt{3d\mathcal B(Z)/2}\right)
 \ge\frac d{1+x}-\frac{3rd}{8g(x+r^2)^2}.
\]
This is nonnegative since $(x+r^2)^2\ge r^4(1+x)$ and $8gr^3\ge320/81>3$. Equality requires $d=0$, hence $\ell=0$, precisely the spectral restriction $\operatorname{spec} A_i\subset\{0,r,1\}$, which also suffices.

\section{The two gaps near the uniform tuple}\label{small}
\subsection{A convex function of a projection sum}
For this section only let $l$ be a scale and put $S'=lS$, $T'=(l^2 H)^{1/2}$. We treat the two rows of the following table.
\[
\begin{array}{c|ccccc}
 & l &p& a_0&b_0&d_0'=l/m\\\hline
 k\ge3 &k&1-k^{-2}&1/5&13/20&k/(k+1)\\
 m\ge6 &m&1-m^{-1}&3/10&17/20&1
\end{array}
\]
By \eqref{var} and operator monotonicity of the square root, $d_0'I\preceq S'\preceq T'\preceq lI$ and $S'\succeq (T')^2/l$. The monotonicity also follows by integrating $X(X+tI)^{-1}t^{-1/2}/\pi$ over $t>0$. Set $e=1-p,\ C=1+p$. After scaling the shift it suffices to show
\[
 U_x=\tr(xI+(T')^2)^{-1}\big(p(T')^2-CS'+I\big)\ge0,
\]
as the roots in the original variable are $1/l,1/(pl)$.

Let $\psi(z)=(z-1)(z-p)/(1+xz^2)$ and extend its restriction to $[p,1]$ by tangent lines at the endpoints to obtain $f$. The slopes outside are $-L_-=-e/(1+xp^2)$ and $L_+=e/(1+x)$. On the middle interval
\[
 (1+xz^2)^3\psi''(z)/2=1+x(-3z^2+3Cz-p)+x^2z^2(3p-Cz)>0
\]
by checking the endpoints of the concave and linear coefficients. Also $\psi\ge f$ on $[1/l,1/d_0']$. On the left use $(1-z)/(1+xz^2)\ge e/(1+xp^2)$, and on the right use $1-e(z+1)\ge0$ after clearing denominators.

For any projections $P_i$ and $B'=l^{-1}\sum P_i$ we have $\tr f(B')\ge0$. Indeed minimize at fixed ranks on the compact unitary orbits. Variations $e^{tZ}P_i e^{-tZ}$ for skew-Hermitian $Z$ imply $[P_i,f'(B')]=0$. The trace differentiation rule for $C^1$ functions follows by approximating the derivative uniformly by polynomials and integrating. Any eigenvalue $z\in(p,1)$ gives a common reducing space, since $f'$ takes its value there only once. The complement projections would sum to $(m-lz)I$, excluded by \eqref{gap} in the first row and by $(0,1)\cap\Lambda_m=\varnothing$ in the second. Elsewhere $f\ge0$.

\subsection{Rounding and the cost of the discarded spectrum}
For each positive eigenvalue $\lambda$ of $A_i$ with unit eigenvector $w$ put $u=l\lambda$, $v=\sqrt{\lambda}w$. Sum with multiplicity over the chosen orthonormal eigenbases. Then $\sum vv^*=I,\ \sum u vv^*=S',\ \sum u^2 vv^*=(T')^2$. Choose $P_i=\mathbf1_{[a_0,l]}(l A_i)$, so $B'=\sum_{u\ge a_0}vv^*/u$. With $h_v=(T')^{-1}v$ direct expansion gives
\begin{align*}
 B'-(T')^{-1}
 &= (T')^{-1}(T'-S')(T')^{-1}
 +\sum_{u\ge a_0}(v-uh_v)(v-uh_v)^*/u\\
 &\quad+\sum_{u<a_0}(uh_vh_v^*-vh_v^*-h_vv^*).
\end{align*}
The trace norm of each term of the last sum is at most $2\|h_v\|\|v-uh_v/2\|\le b_0\|h_v\|^2+b_0^{-1}\|v-uh_v/2\|^2$. In a $T'$-eigenbasis write $t$ for its eigenvalues with repetition and $s_t$ for the associated diagonal entries of $S'$. The cost per coordinate is bounded by $c(t)|(v-uh_v)_t|^2$ with
\[
 c(t)=\frac{b_0+(t-a_0/2)^2/b_0}{(t-a_0)^2},
\]
since the quotient increases with $a_0<t$ and decreases with $t$. Also $\sum_v|(v-uh_v)_t|^2=2(t-s_t)/t$. Integrate the trace derivative on the segment from $(T')^{-1}$ to $B'$. The first two terms of the expansion are positive semidefinite, so
\[
 \tr f(B')-\tr f((T')^{-1})\le
 \sum_t(t-s_t)\left[\frac{L_+}{t^2}+\frac2t\max\{L_+/a_0,c(t)L_-\}\right].
\]
Multiplying the bracket by $(x+t^2)/e$ gives an upper bound
\[
 D(t)=\max(1,t^{-2})+\frac2t\max\{a_0^{-1}\max(t^2,1),c(t)\max(t^2,p^{-2})\}.
\]
Now $U_x=\sum_t[\psi(1/t)+C(t-s_t)/(x+t^2)]$. It suffices to cover any excess $(eD(t)-C)(t-s_t)$ by $(x+t^2)(\psi(1/t)-f(1/t))$. For $t\ge1/p$ the latter is at least $(pt-1)^2$ by $(x+t^2)/(1+xp^2)\le t^2$.

In row one $c(t)\le520/121<13/3$. For $t\le1$ we have $D(t)\le16/9+(8/3)\max(5,351/64)<17$, and for $1\le t\le1/p$ we have $D(t)\le1+2\max(45/8,351/64)<17\le C/e$. Beyond this $D(t)=1+10t$. Using $t-s_t\le t-t^2/k$, it suffices when the excess is positive to check
\[
 k^2(pt-1)^2-(10t-2k^2+2)(t-t^2/k)\ge0.
\]
For $k\ge6$ the subtracted term is nonpositive. For $k=3,4,5$ the polynomials are respectively $10t^3/3-74t^2/9+9$, $5t^3/2-55t^2/16+16$, $2t^3+86t^2/25+25$, positive for $t\ge0$ by differentiation.

In row two $c(1)=170/49,\ c(6/5)<10/3$. On $[1,6/5]$ we get $D(t)\le1+2(170/49)(6/5)^2<11\le C/e$. Above $6/5$ we have $D(t)=1+20t/3$. With $U_i=mA_i$,
\[
 (T')^2-I=m^{-1}\sum_i(U_i-I)^2(U_i+2I)\preceq(m+2)(S'-I).
\]
Hence $t-s_t\le(t-1)(m+1-t)/(m+2)$. Multiply
\[
 m(pt-1)^2-\left(20t/3-2m+2\right)(t-1)(m+1-t)/(m+2)
\]
by $3m(m+2)$ and set $j=t-1,\ h=m-6$. The result is
\[
 (3j^2+6j)h^3+(28j^2+76j)h^2+
 (20j^3+29j^2+258j+3)h+60j(2j^2-3j+2)+24>0 .
\]
Thus in both rows $U_x\ge\tr f(B')\ge0$.

\section{Finite identities and cancellation of the quartic term}\label{finite}
For a word list $W_i$ depending on a distinguished index $i$ define
\[
 \mathcal G(F,W)=\sum_{i,a,b}F_{ab}\Rea\tr(W_{i,a}^*A_iW_{i,b}).
\]
It is nonnegative for a real symmetric $F\succeq0$ by the Gram representation using $\sqrt{A_i}W_{i,a}$. The following finite identities have integer witnesses in \file{anchor.py} and \file{mixed.py}. We describe the coefficient checks as part of the proof.

\subsection{The two smallest uniform nodes for four and five summands}
Put $C=(1/m+1/k)S-I/(mk)$. With an auxiliary Hermitian $X$ consider
\[
 Q_x(X)=\tr[I-2X(xI+C)+X(xI+H)X(xI+C)] .
\]
At $X=(xI+H)^{-1}$ this is the desired trace. In each list let $B_a$ denote the matrices indexed by the first $k$ positions after exchanging $i$ and $m$. Start with $I,X$. For each $a$ append $B_aX,XB_a$, then for each $b$ append $B_aB_bX,XB_aB_b,B_aXB_b$. Call the list $W$ and replace its first entry by $I-xX$ to form $W_x$. This replacement gives all entries the same denominator $x+j^{-2}$ at a uniform equality tuple on $j$ entries. It permits fixed Gram matrices over the entire half-line. The certificate checks
\[
 NQ_x(X)=\mathcal G(F,W_x)+x\mathcal G(G,W),\qquad F,G\succeq0 .
\]
The integer data have the following sizes and ranks.
\[
\begin{array}{c|rrrr}
m&\text{size}&\rank F&\rank G&N\\\hline
4&35&31&30&15120000\\
5&58&53&52&161280000000
\end{array}
\]

\subsection{A mixed inverse trace for triples}
\begin{theorem}\label{mixed}
For real $h$ of degree at most two, $\tr W^{-1}\ph(h)\ge0$ for every triple in every dimension and every nonzero nonnegative combination $W$ of $I,S,H,M_4$ if and only if $h$ is nonnegative at $U,B,T,V$.
\end{theorem}
\begin{proof}
The four tests are realized by scalar supports and the projection sum $3/2$. Normalize nonzero admissible quadratics by the sum of their four values. This gives a compact polygon since evaluation is injective. Each vertex vanishes at two or more nodes. The downward quadratic with extreme roots follows from \eqref{chord}. The three adjacent upward pairs $(u,v)$ have the following data for $D=d_0I+d_1S+d_2H$.
\[
\begin{array}{c|c|r|c}
(u,v)&(d_0,d_1,d_2)&N&\text{ranks of }F_3,F_4,G\\\hline
(U,B)&(1,-5,6)&311904000000&25,25,22\\
(B,T)&(2,-7,6)&104324371200000&24,24,21\\
(T,V)&(2,-5,3)&701784000000&25,25,22
\end{array}
\]
Move along $W+tD$ until the $S$ coefficient vanishes, using \eqref{log}. Set
\[
 a_j=\frac{v^{j-1}-u^{j-1}}{v^2-u^2},\quad b_j=u^{j-1}/a_j-u^2,\qquad j=3,4 .
\]
For $Y=I-tX$ let $Z(X,Y)$ have the nine integer coefficients at the end of each data record in the ordered list
\[
 Y,\ X,\ SX,\ XS,\ \sum_i A_iXA_i,\ HX,\ XH,\ \sum_i A_i^2XA_i,\ \sum_i A_iXA_i^2 .
\]
Replace the first two coefficients $z_0,z_1$ by $z_0/a_j,z_1-b_jz_0$ to obtain $Z_j$. The identities verified for all real $t$ are
\begin{equation}\label{mixid}
 N\tr XD+\Rea\tr (Y-M_jX)Z_j(X,Y)
 =\mathcal G(F_j,W')+t\mathcal G(G,V'),\qquad F_j,G\succeq0.
\end{equation}
Here $V'$ consists of the preceding small-$m$ list for $m=3$ without $I$, followed by all $B_aB_bB_cX$ in lexicographic order, and $W'=(Y,B_1Y,B_2Y,V')$. Their sizes are $25,28$.

Up to a positive scale the new weight is $\widetilde W=\lambda I+\sum_{j=3,4}\theta_jM_j/a_j$ with $\lambda,\theta_j\ge0,\ \sum\theta_j=1$ unless scalar, which follows by continuity. Set $X=\widetilde W^{-1}$, $\rho=\lambda+\sum\theta_j b_j$, $Y=I-\rho X$. Substitute $X/a_j,\ a_j(\rho-b_j)$ for $X,t$ in \eqref{mixid} and multiply by $a_j$. Then $a_j Z_j(X/a_j,Y+b_jX)=Z(X,Y)$. On averaging with weights $\theta_j$ the multiplier vanishes since $I-\widetilde W X=0$. The last terms add to $\lambda\mathcal G(G,V')$ by homogeneity. The remaining Gram terms are nonnegative, proving the assertion.
\end{proof}

\paragraph{Reproducing the identities.}
Both scripts implement the following finite algorithm. The empty word represents $I$. A coefficient of a power of the real shift is stored separately.
\begin{quote}\ttfamily\small
Enumerate word pairs in row order. Relabel ordinary indices jointly\\
by first occurrence, keeping X fixed. Identify exchanged pairs.\\
Decode one integer per orbit per matrix in first-occurrence order.\\
For each Gram matrix, eliminate positive pivots by Schur complements.\\
Reject negative pivots or a zero diagonal with a nonzero active row.\\
Expand the two sides, substituting the last A by I minus the others.\\
Map each real trace word to its least rotation or reversed rotation.\\
Accumulate signed coefficients and require every difference to vanish.
\end{quote}
The counts of shift and word classes are $1206,4288$ for the anchors and $656,660$ for each pair of mixed identities. All differences vanish. Cyclicity and conjugation of the trace justify these reductions over complex matrices. Both smaller-root pairs for $m=3$ now follow from Theorem~\ref{mixed}. This completes Lemma~\ref{gaps} and Theorem~\ref{cubic}.

\begin{corollary}\label{cancel}
For $m=3,R=4$ put $\gamma_*=\min_{j=1,2,3}a(1/j)/b(1/j)$. The intersection of the lifting set with $\alpha_4=c_3\beta_4$ is exactly
\[
 \alpha_4=\gamma_*\beta_4,\qquad a(T)\ge\gamma_* b(T).
\]
\end{corollary}
\begin{proof}
When the leading term cancels at $c_3$, the scalar difference has minimum zero and the uniform-support argument gives $c_3=\gamma_*$. Necessity follows by the projection test. Conversely Theorem~\ref{mixed} and \eqref{log} give lifting at $\gamma_*$, attained at a scalar tuple.
\end{proof}
\section{A complete quartic slice}\label{slice}
The denominator can restore a finite test even in the range of Theorem~\ref{high}.
\begin{theorem}\label{face}
Let $m\ge3$, $P=cI+wS+s_0 M_3+t_0M_4$ with nonnegative coefficients and $Q=dS$, $d>0$. If $c=0$ the pair always lifts. Otherwise put $s=s_0/c,\ t=t_0/c$, $k=m-1$, $x=k/m$, $\beta'=k-1/k$ and
\[
 g(y)=y+s/y+t/y^2,\qquad D_{a,b}=\frac{s}{ab}+\frac{a+b}{a^2b^2}t .
\]
Lifting is equivalent to the union of the following conditions.
\[
 D_{1,1/x}\le1,\qquad
 D_{j,j}=1\ \text{for some integer }2\le j\le m-2,\qquad
 D_{\beta',k}\ge1 .
\]
The sharp constants are $(w+c\gamma)/d$ with $\gamma=g(1),g(j),\min(g(k),g(m))$ respectively. In particular $P=I+tM_4,\ Q=S$ lifts exactly on
\[
 [0,1/(x(1+x))]\ \cup\ \{j^3/2:2\le j\le m-2\}\ \cup\
 [k^2(\beta')^2/(k+\beta'),\infty).
\]
\end{theorem}
\subsection{Why three quartic endpoint estimates suffice}
First set $c=d=1,w=0$. If a uniform support of size $j$ minimizes the scalar ratio, compare $g(j)$ with $g(\sigma)$ at projection sums, using $g(b)-g(a)=(b-a)(1-D_{a,b})$. For $j=1,k$ take $\sigma=1/x,\beta'$ respectively. For $j=m$ compare with $k$ and use monotonicity of $D$ in each index. For central $j$ use the two-sided sequence from Section~2.

If no uniform support minimizes, $t>0$ by Theorem~\ref{cubic}. With $\gamma=c_m$ minimize $1+\sum_i h(x_i)$, $h(z)=s z^3+t z^4-\gamma z^2$. The derivative first decreases then increases on the positive axis. At two positive values $u<v$ the equal derivatives give
\[
 2\gamma=3s(u+v)+4t(u^2+uv+v^2),\quad
 \frac{-h''(u)}{v-u}=3s+4t(2u+v),\quad
 \frac{h''(v)}{v-u}=3s+4t(u+2v).
\]
Two small entries or one small and two large entries violate the second variation test as before. Hence $u+v=1$. With $z=uv\in(0,1/4)$ the zero minimum gives
\[
 s/2+t(1-2z+2z^2)=1,\qquad \gamma=3s/2+2t(1-z).
\]
On this segment $g(3/2)<\gamma$. Indeed at $s=2$ this is $17/6<3$, and at $s=0$ multiply the difference $\gamma-g(3/2)$ by $1-2z+2z^2$ to get $1/18+z-3z^2>0$. Three projections with sum $3I/2$, padded with zeros, exclude lifting.

For sufficiency, normalized numerators at convex combinations of parameters with a positive affine target constant are convex combinations of the normalized endpoints, with weights proportional to their target constants. Apply concavity of $\log\det$ (also immediate by differentiating twice). The first region is a triangle. Its origin and cubic vertex follow from $S\preceq I$ and Example~\ref{toy}. On the central lines $1+s z^2+t z^3-g(j)z$ is convex on the nonnegative axis with a double zero at $1/j$. In the last region cut at $D_{k,m}=1$. The part with $D_{k,m}\le1$ is the convex hull of the four axis intercepts of the two lines, with target $g(k)$. Both cubic intercepts follow from Example~\ref{toy}. Beyond that line add nonnegative multiples of $M_3,M_4$ using $M_3\succeq S/m,\ M_4\succeq S/m^2$. The latter follows by scalar Jensen on the probability weights from $\ph$ in each unit vector. These inequalities also handle $c=0$ with constant $(w+s_0/m+t_0/m^2)/d$. Adding $wS$ preserves lifting by normalized convexity and preserves every strict projection obstruction. Rescaling proves the reduction. We must establish the pure quartic estimates at
\[
 t_L=\frac1{x(1+x)},\qquad t_R=\frac{k^2(\beta')^2}{k+\beta'},\qquad
 t_A=\frac{m^2 k^2}{2m-1}
\]
with targets $1+t_L,\ k+t_R/k^2,\ m+t_A/m^2$.

\subsection{The first intercept}
Set $a=1/x$, $H_0=I-(1+a)S+aM_3$, $D=H_0+S-\mathcal E(S)$ and $V_0=\ph((1-z)(z-x)^2)$. To retain the defect in \eqref{E}, use the block projection $P_{li}=\sqrt{A_l}\sqrt{A_i}$, $Q'=I-P$ and coordinate inclusions $J_i$. For $l\ne i$ put $C_{li}=Q'J_lP_{li}+Q'J_iA_i/k$. Since $\sum_{l\ne i}Q'J_lP_{li}=-Q'J_iA_i$, expansion gives
\[
 \sum_{l\ne i} C_{li}^*C_{li}=\sqrt{A_i}(I-S)\sqrt{A_i}-a A_i^2(I-A_i),
 \qquad \sum_{i,l\ne i} C_{li}^*C_{li}=D .
\]
Write $t=t_L$, $F=I+tM_4$, $b=(1+2x)/(1+x)$, $\rho=1/[x(1+2x)]$,
$N=(1+t-b)S+b\mathcal E(S)$. Then $F-N=b(D-\rho V_0)$ and $1+t\ge b$. The eigenvalue list of $\mathcal E(S)$ is a doubly stochastic average of that of $S$, by taking squared matrix entries of the Kraus operators between the two eigenbases and summing. Thus $\log\det N\ge n\log(1+t)+\log\det S$. By \eqref{log}, the lower bound $F^{-1}\succeq I/(1+t)$ and the chord majorant for $(1+ty)^{-1}$ on $[0,1]$, it suffices to prove
\begin{equation}\label{left4}
 \tr D\ge\rho\tr(((1+t)I-tM_4)V_0).
\end{equation}

For $k\ge3$ compress $C_{li}$ onto $\ran Q'J_l$. The projection is $Q'J_l(I-A_l)^+J_l^*Q'$, where $+$ denotes the inverse on the support extended by zero. Also $J_l^* C_{li}=-(A_l-xI)P_{li}-P_{li}(A_i-xI)/k$. For ordered eigenvectors of different colors with eigenvalues $u,v$, write $\mu=uv|\langle e_u,e_v\rangle|^2$, $X=u-x,Y=v-x$. Terms with eigenvalues zero or one have zero weight. Consequently
\[
 \tr D\ge\sum\mu\frac{(X+Y/k)^2}{1-u},\quad
 \tr V_0=\sum\mu X^2,\quad
 \tr M_4 V_0=\sum\mu X^2[u^4+(1-u)v^3].
\]
Here the marginal sum is $u(1-u)$ and the same-color contribution to $M_4$ is $u^4$. After symmetrizing it suffices that
\[
 G=(1-v)(X+Y/k)^2+(1-u)(Y+X/k)^2
 -\rho(1-u)(1-v)\sum_{\rm swap} X^2[1+t-t(u^4+(1-u)v^3)]\ge0,
\]
where the sum has the displayed term and its interchange. For $XY\ge0$ use $\rho(1+t)\le1$ (substitute $x\ge3/4$). Otherwise take $u=x(1-p),\ v=x+(1-x)q$, $p,q\in[0,1]$, after a possible swap. Here and below we give reproducible finite polynomial checks directly in the proof. With $k=3+h$ perform the following operations over $\mathbb Q$.
\begin{quote}
For $(p,q)=(r,rz),(rz,r)$ expand
$k^2(k+1)^4(2k+1)(3k+1)G/r^2=\sum c_{ij}(h)r^iz^j$.
The bidegrees are $(6,7)$. For $I=0,\ldots,6$ and $J=0,\ldots,7$, form
$\sum_{i\le I,j\le J}c_{ij}(h)\binom Ii\binom Jj/(\binom6i\binom7j)$.
Count negative power coefficients in $h$ in each list of $56$ polynomials. The counts are $0,0$.
\end{quote}
These are the Bernstein coefficients on the unit square, by expanding each monomial with the binomial theorem. The two substitutions cover the square and $r=0$ follows by continuity. For $m=3$ we use $M_4\succeq3S-2I$ from $z^3\ge3z-2$. The stronger inequality
\begin{equation}\label{small4}
 \tr[H_0-\rho((1+3t)I-3tS)V_0]\ge0
\end{equation}
is verified below.

\subsection{The two other intercepts}
For $t_R$ take $(N,\ell)=(m-1,2)$ with $N\ge3$, and for $t_A$ take $(N,\ell)=(m,1)$ with $N\ge7$. Locally put
\[
 e=N^{-\ell},\quad p=1-e,\quad q=p/(1+p),\quad r=pq,\quad C=1+r,\quad F(y)=1+r y^3,\quad d=N/m.
\]
Then $t=rN^3$ and the intended constant is $NC$. Set $S'=NS,\ Y=(N^3 M_4)^{1/3}$. We prove $\tr(I-CF(Y)^{-1}S')\ge0$, which suffices by \eqref{log}. Use
\[
 \psi(z)=1-\frac{Cz^2}{z^3+r}=\frac{(z-1)(z-p)(z+q)}{z^3+r},\qquad
 L=\frac{e(1+q)}{C},\quad J=\frac{e(p+q)}{p^3+r}.
\]
The tangent extensions from $[p,1]$ are $J(p-z)$ and $L(z-1)$. The resulting $f$ is convex and $f\le\psi$ on $[0,1/d]$. Indeed $\psi''=-2C(z^6-7rz^3+r^2)/(z^3+r)^3$, and $1\le z^3/r\le6$ on $[p,4/3]$ since $p\ge6/7$. To the left of $p$ the second derivative changes from negative to positive once, so the minimum difference from the tangent is at an endpoint, and $1\ge pJ$. Also $J/L=(2+p)/(p(1+2p))\ge1$. The projection argument of Section~\ref{small} applies unchanged.

Use the same spectral vectors, now $u=N\lambda$. Then $\sum u^3 vv^*=Y^3$ and $dI\preceq S'\preceq Y\preceq NI$. For the middle inequality compress the diagonal matrix of $u^3$ by the isometry with rows $v^*$. The cube root dominates the compression of the cube root by the integral representation $x^{1/3}=c_0\int_0^\infty s^{-2/3}x/(x+s)\dd s$ (normalize at one) and the inverse compression inequality from the Schur complement. The rounding identity in Section~\ref{small} holds with $Y$ in place of $T'$ by direct expansion. Choose $(a,b)=(1/5,13/20)$ for $\ell=2$, $(27/100,173/200)$ for $\ell=1$ as cutoff and trace-norm parameter. In a $Y$-eigenbasis with $h_v=Y^{-1}v$ the replacement for the variance formula is
\[
 \sum_v (u+2y)(y-u)^2 |(h_v)_y|^2=3(y-s_y),
\]
by expanding the cubic. For $u<a$ the quotient $[b+(y-u/2)^2/b]/[(y-u)^2(u+2y)]$ increases in $u$, since its logarithmic derivative is at least $-1/(y-u/2)+2/(y-u)-1/(u+2y)>0$. Thus the cost per $y-s_y$ is at most
\[
 D(y)=L/y^2+\frac3{a+2y}\max\{L/a,\ J[b+(y-a/2)^2/b]/(y-a)^2\}.
\]
The desired trace is $\sum_y[\psi(1/y)+C(y-s_y)/F(y)]$. Since $0\le y-s_y\le y-d$, it suffices to check the following list with $E=C/F(y)-D(y)$.
\[
\begin{array}{c|l}
 [1,1/p]&E\ge0\\
 {}[1/p,N]&1-Cy/F(y)-J(p-1/y)+(y-d)E\ge0\\
 {}[d,1]\quad(\ell=2)&1-Cy/F(y)-L(1/y-1)+(y-d)E\ge0 .
\end{array}
\]
For clarity, the complete rational expansion algorithm for this check follows.
\begin{quote}
For $(\ell,N_0)=(1,7),(2,3)$ and each choice of the two branches in $D$, loop over the indicated rows $[A,B]$. Reduce $(A+wB)/(1+w)=Y_0/Y_1$ to polynomial terms with positive denominator for $N\ge N_0,w\ge0$. Reduce the left side to numerator and denominator in $\mathbb Q[N,y]$, choosing positive denominator at $N=N_0,y=1$. For each of the two polynomials $\sum_i c_i(N)y^i$ of degree $b'$ in $y$, expand $\sum_i c_i(N)Y_0^iY_1^{b'-i}$ at $N=N_0+v$ in $v,w$. In the four tests for $\ell=1$ and the six for $\ell=2$, every constant term is positive and the number of negative coefficients is zero. The same check holds for $Y_0,Y_1$.
\end{quote}
This proves all the inequalities, using continuity at the upper endpoints.

\paragraph{Exceptional sizes.}
For $t_R$ with $m=3$ and $t_A$ with $3\le m\le6$, the certificate \file{quartic.py} proves for Hermitian $X$ and the specified target $\gamma$ that
\[
 \tr(\gamma I-2\gamma XS+X^2 S+t X M_4 X S)\ge0 .
\]
Insert $X=\gamma(I+tM_4)^{-1}$ and apply \eqref{log}. In order \eqref{small4}, $t_R$, then the four $t_A$ tests have multipliers
$75600,7560000,216000,18144000,28800000,1485000000$. Each multiplied expression equals $\mathcal G(F,W)+\sum_{a,b}G_{ab}\Rea\tr(V_a^*V_b)$ with both matrices positive semidefinite. For the first test omit the second term and take all words through length three in the two other colors in length-lexicographic order. Otherwise extend the anchor list with $s$ colors by all single colors and ordered color pairs in lexicographic order. Use this list on the $m-1$ remaining colors in increasing order for $W$, and on all $m$ colors for $V$, appending $A_j^2 X A_l$ for all ordered pairs to $V$. The orbit algorithm of Section~\ref{finite} applies with $A_1$ eliminated and rotations alone used for trace matching. This finishes Theorem~\ref{face}.
\section{Four or more summands and a quartic obstruction}\label{four}
\subsection{A relative stability estimate}
Let $m,R\ge4$, $1<\lambda<2$, $b=1/\lambda$, $r=1-b$. Put
\[
 k(x)=x(1-x),\quad h_0(x)=k(x)(x-b)^2,\quad h_\eps=h_0-\eps k,\qquad 0\le\eps\le1.
\]
Set $\beta_0=8R$, $\beta_j=4$ for $j\ge1$, $\alpha_j=\beta_j+[x^j]h_\eps$. The nonconstant differences are $b^2-\eps,-2b-b^2+\eps,1+2b,-1$ and zeros. Thus all coefficients are positive and $8RI\preceq P,Q\preceq16RI$. With $E=\sum_i\tr h_0(A_i)$ and $T=\sum_i\tr k(A_i)$, integration along the segment from $Q$ to $P$ gives
\begin{equation}\label{integration}
 \log\det P-\log\det Q\ge (E-2\eps T)/(16R)
\end{equation}
by bounding the inverse separately on the two positive terms. On the simplex $\sum k(x_i)(1-2x_i)=6\sum_{i<j<l}x_ix_jx_l\ge0$, so the $k$-weighted mean is at most $1/2$ when defined. Jensen gives $E\ge(b-1/2)^2T$ there, sharp at two equal coordinates. Vertices always give ratio one. Hence $c_m=1$ precisely for $\eps\le(b-1/2)^2$.

Let $\Lambda_{m,\le N}$ impose dimension at most $N$ in $\Lambda_m$, with $N=\infty$ allowed. Set $\delta_N=\dist(\lambda,\Lambda_{m,\le N})$. On the scalar interval just found, the values passing all dimensions up to $N$ form a closed interval $[0,\tau_N]$ by monotonicity and continuity. We claim
\begin{equation}\label{twoside}
 \frac{r^2\delta_N^2}{1200m}\le\tau_N\le
 \inf_{\sigma\in\Lambda_{m,\le N},\ \sigma>1}(1/\sigma-b)^2 .
\end{equation}
The upper bound follows by substitution of $\Pi_i/\sigma$. For the converse, on any space of dimension $q\le N$,
\begin{equation}\label{projdist}
 \HS{\sum_iY_i-\lambda I}^2\ge q\delta_N^2
\end{equation}
for projections $Y_i$. Minimize at fixed ranks on the unitary orbits. At a minimum, varying each factor separately gives $[Y_i,\sum_jY_j]=0$. Each eigenspace of the sum realizes a scalar sum in the stated range. This argument works equally for arbitrary prescribed Hermitian spectra.

The essential estimate is $E\ge r^2\delta_N^2 T/(600m)$. An error proportional to the full dimension would lose all information in the presence of large vertex blocks. Take spectral projections $Z_i,F_i$ of $A_i$ on $[(1+b)/2,1]$ and $[b/2,(1+b)/2)$ respectively. Put $H=\sum Z_i,\ B'=b\sum F_i,\ L=\sum\rank F_i$. On the outer two regions $h_0\ge r^2 k/4$ and the squared distance to the respective endpoint is at most $k$. In the middle $k\ge br/4$. Therefore
\[
 \sum_i\HS{A_i-Z_i-bF_i}^2\le4E/r^2,\quad
 T\le4E/r^2+L/4,\quad \sum_i\tr Z_i(I-A_i)\le8E/r^2.
\]
Since $Z_j\preceq2A_j$, $\sum_{i\ne j}\tr Z_iZ_j\le16E/r^2$. For the map $J$ summing inclusions of the ranges of $Z_i$ this sum is $\HS{J^*J-I}^2$. Round $H=JJ^*$ at $1/2$ to $Z$, and put $W=I-Z,\ q=\rank W$. Comparing nonzero spectra and rounding gives
\[
 \HS{H-Z}^2\le16E/r^2,\qquad
 \HS{W-B'}^2\le(32+8m)E/r^2\le16mE/r^2 .
\]
As $\HS{B'}^2\ge L/4$, this implies $T\le2q+33mE/r^2$. Also $Z\preceq2H$, $F_i\preceq4A_i$ and $Z_iF_i=0$ give $\sum_i\tr ZF_i\le8\sum_j\tr Z_j(I-A_j)\le64E/r^2$. Round $X_i=WF_iW$ at $1/2$ on $\ran W$ to projections $Y_i$. Then
\[
 \sum_i\HS{X_i-Y_i}^2\le\sum_i\tr(X_i-X_i^2)=\sum_i\HS{ZF_iW}^2\le64E/r^2.
\]
By \eqref{projdist},
\[
 q\delta_N^2\le2m\sum_i\HS{X_i-Y_i}^2+2\lambda^2\HS{W-B'}^2\le256mE/r^2.
\]
This also holds for $q=0$. Thus $T\delta_N^2\le545mE/r^2$ since $\delta_N\le1$. Combining with \eqref{integration} proves \eqref{twoside}, using $\delta_N\le2-\lambda$ to stay in the scalar interval. In particular $\tau_\infty=0$ exactly on $\overline{\Lambda_m}\cap(1,2)$. For $\lambda\ge m/(m-1)$ we may bound the upper end by $\delta_\infty^2$ since $m/(m-1)\in\Lambda_m$.

\subsection{A single polynomial curve and prescribed first failures}
Let $f(t)=t^2-mt+m$, let $a$ be its smaller root and set $F(t)=(m-t)/(m-1-t)$. Then $1<a\le2$, $F(a)=a$ and $F(t)-t=f(t)/(m-1-t)>0$ on $[0,a)$. This increasing convex map is the composition of the two reflections, reversible on its image in this interval. Thus
\[
 u_j=F^j(0)<v_j=F^j(1/2)<w_j=F^j(1)<u_{j+1},\qquad j\ge1,
\]
tend to $a$, with $u_j,w_j\in\Lambda_m$ and no point of $\Lambda_m$ between them. Write $G=F^j=(At+B)/(Ct+D)$ using determinant one and positive denominator on $[0,1]$. Convexity gives $C\le0$, and $D+C>0$. Thus
\[
 \dist(v_j,\Lambda_m)=v_j-u_j=\frac1{2D(C/2+D)}
 \ge\tfrac14 G'(1/2)=\frac{f(v_j)}{4f(1/2)}\ge\frac{f(v_j)}{4m}
\]
by $f(F(t))=F'(t)f(t)$. Choose
\[
 \eps=\frac{(1-1/\lambda)^2 f(\lambda)^2}{20000m^3},\qquad 1<\lambda<a.
\]
Multiplying both coefficient vectors by $\lambda^2$ gives a polynomial curve of degree at most six. Since $0<f(\lambda)\le m(2-\lambda)$ it stays in the scalar interval. By \eqref{twoside} it lifts at every $v_j$ and fails at every $u_j$. A semialgebraic subset of a line has finitely many components, which proves the first nonsemialgebraicity assertion.

For any $q\ge2$, iterate the same $F$ with $m=4$ from $1$ in dimension one. The step from $2-1/l$ in dimension $l$ gives $2-1/(l+1)$ in dimension $l+1$ by the kernel rank formula. Pad by zero projections and set $\lambda=2-1/q$, $\eps=r^2/(20000m q^4)$. This lies inside the scalar interval. Every scalar projection sum in dimension less than $q$ has reduced denominator less than $q$ by taking traces, hence distance at least $1/q^2$ from $\lambda$. Equation~\eqref{twoside} proves passage below $q$, and the exact sum gives strict failure at $q$.

\subsection{Even individually weighted projections can miss a failure}
\begin{proposition}\label{weighted}
For every $m\ge3,R\ge4$ there are positive rational coefficients with $C_m=1<c_m$ such that $P\succeq c_m Q$ on every feasible tuple $A_i=x_i\Pi_i$.
\end{proposition}
\begin{proof}
Set $u=1/m$, $\Delta=1/(m(m-1))$, $h=\Delta/(8m)$, $d=u-h$, $e=u+(m-2)h$, $F(y)=(y-d)^2(y-e)^2$. Use $\beta_0=16(m+R)$, $\beta_j=8$ for $j>0$, $\alpha_0=\beta_0+m d^2e^2$ and $\alpha_j=\beta_j+[y^j]F$ otherwise. All coefficients are positive and $P-Q=\sum F(A_i)\succeq0$. Scalar equality would require $m/(m-1)$ entries equal to $e$, impossible. At the uniform tuple comparison gives $(c_m-1)Q\preceq2m(m-2)^2 h^4I$ everywhere since $Q\preceq2\beta_0 I$.

For a weighted projection tuple put zero weight on zero projections. If all weights are below $u+\Delta/2$, any $m-1$ terms sum to strictly less than $I$, so every term is invertible and scalar. Otherwise the terms at or above the threshold sum to at least $I/(2m)$. Their weights are at distance at least $\Delta/4$ from both roots. Hence $\sum F(A_i)\succeq\Delta^4I/(512m)\succ2m(m-2)^2h^4I$. On the other hand compress the coordinate vectors of $\R^m$ to $\mathbf1^\perp$ and normalize. Their rank-one projections sum to $mI/(m-1)$ since each squared length before normalization is $(m-1)/m$. For these projections the positive tuple $A_i=dI+(e-d)\Pi_i$ sums to $I$ and $P=Q$.
\end{proof}

\section{The ternary quintic obstruction}\label{five}
\subsection{A reflection with two positive spectral values}
Only finitely many scalar sums occur for three projections, by \eqref{gap} and complements. Instead consider $X_1+X_2+X_3=I$ with spectra in $\{0,a,b\}$, $0<a<b$. A formal $b>1$ is allowed and then cannot occur. Let $d,h$ be total multiplicities of zero and $b$ in dimension $n$. For $b>1/2$ form $Z_i=(bI-X_i)/(3b-1)$. Their sum is $I$ and positive eigenvalues are strictly below one. Stack $Z_i^{1/2}$ to an isometry into $\bigoplus_i\ran Z_i$ and compress the coordinate projections to its orthogonal complement. The complement has positive dimension by taking traces. The nonzero spectrum of each compression consists of $1-z$ for positive eigenvalues $z$ of $Z_i$, by interchanging the two Gram products on the coordinate block. Thus the parameter and multiplicity maps are
\[
 F(a,b)=\left(\frac{2b-1}{3b-1},\frac{2b-1+a}{3b-1}\right),\qquad
 (n,d,h)\longmapsto(2n-h,3n-2h,3n-d-h).
\]
This is reversible at the level of existence. Apply the compression again (both output values are strictly below one), then undo the affine map. The positive multiplicities and original dimension return, even for absent spectral values.

For $s=a+b-1>0$ the second step is legal since the new larger value exceeds $1/2$. Squaring gives
\begin{equation}\label{twostep}
 F^2(a,b)=\left(\frac{a+s}{1+3s},\frac{b+2s}{1+3s}\right),\quad
 (n,d,h)\longmapsto(n+d-h,2d-h,d).
\end{equation}
For $a=1/3,\ b=2/3+1/t$ this adds three to $t$. Starting with $(I,0,0)$ at $t=3$ gives $(n,d,h)=(q,q+1,q)$ at $t=3q$. Conversely at $3q$, traces force $d=(1+1/q)h$. If $h>0$, the positive integer $d-h$ is invariant and $q-1$ backward steps leave positive dimension, so $n\ge q$.

\subsection{Uniform exclusion and rounding}
For spectra as above and sum $\sigma I$, a block containing $b$ satisfies
\begin{equation}\label{exclude}
 |\sigma-1|\ge1/(100t^2)
\end{equation}
if $t=3q,\ q\ge2,\ n<q$ or if $t=3j+2,\ j\ge1$ in any dimension. In the first case use the preceding exclusion and integrality of $3tn\sigma$. In the second suppose $|\xi|=|\sigma-1|\le1/(100t^2)$ and divide by $\sigma$. After $i$ inverse double steps the parameters are
\[
 D_i=1-3i/t+(1+3i)\xi,\quad
 a_i=1/3-\xi/(3D_i),\qquad b_i=2/3+(1/t-2\xi/3)/D_i .
\]
Substitution in \eqref{twostep} verifies the recurrence. For $0\le i\le j$ we have $D_i\ge1.99/t$, $1/4<a_i<1/2$, $b_i>2/3$ and $a_i+b_i-1=(1/t-\xi)/D_i>0$. Thus each reversal is valid. Since $D_j\le2.01/t$, $b_j>1$. All three matrices must be full rank, as the other two sum to at most $2a_j I\prec I$. Therefore $d=h=0$ there and also after pushing forward, a contradiction.

For $t\ge5$ put $K(x)=x(x-a)^2$, $H(x)=K(x)(x-b)^2$, $\eps=10^{-8}t^{-4}$. Use $\beta_0=16R$, $\beta_j=8$ for $j>0$, $\alpha_j=\beta_j+[x^j](H-\eps K)$. The coefficient magnitudes of $H,K$ are bounded by $6,1$ respectively, so the vectors are positive and $16RI\preceq P,Q\preceq32RI$. Let $E=\sum_i\tr H(A_i)$ and $T=\sum_i\tr K(A_i)$. Round each spectrum to its nearest values in $\{0,a,b\}$, obtaining $X_i$ with total multiplicity $h$ at $b$. Then
\[
 \sum_i\HS{A_i-X_i}^2\le216E,\qquad T\le36E+h .
\]
Indeed, below $a/2$ one has $H(x)\ge x/144$, between the midpoints $H(x)\ge(x-a)^2/216$, and above $(a+b)/2$ one has $H(x)\ge(x-b)^2/72$. On the first two intervals $|x-b|\ge1/6$, and on the last $K\le1$.

Minimize the squared distance of the sum to $I$ on the three unitary orbits as in \eqref{projdist}. The scalar blocks containing $b$ have total dimension at least $h/3$. In the ranges of \eqref{exclude} this gives
\[
 h/(3\cdot10^4 t^4)\le\HS{\sum X_i-I}^2\le648E .
\]
Thus $T\le(36+19440000t^4)E$ and $E\ge2\eps T$. Integration as in \eqref{integration} proves passage. Both sequences include dimension one in the passage range, and the uniform triple attains equality, so $c_3=1$. At $t=3q$ the exact realization in dimension $q$ gives $P-Q=-\eps\sum K(X_i)\preceq0$ and nonzero, hence strict failure. At $t=3j+2$ every dimension passes. The coefficients are polynomials of degree at most four in $1/t$. The two sequences interlace at zero, completing Theorem~\ref{high}.
\section{The ternary quartic with a nonpositive leading difference}\label{negsec}
\subsection{Two quantifiers and a planar family}
Absorb $c_3>0$ into the denominator. A scalar-sharp direction is a real polynomial $h$ of degree at most three for which $\sum_i x_i h(x_i)$ has minimum zero on the scalar simplex. Write $D=\ph(h)$. Say that $h$ is \emph{universal} if
\begin{equation}\label{univ}
 \tr\ph(p)^{-1}D\ge0
\end{equation}
for every triple in every dimension and every nonzero polynomial $p$ of degree at most three with nonnegative coefficients. This is equivalent to lifting for all feasible pairs $\ph(p\pm\lambda h)$, $\lambda>0$, where feasibility requires nonzero nonnegative coefficient vectors on both sides. Indeed apply \eqref{log} at the numerator. Conversely first perturb every coefficient of $p$ upwards, differentiate the log determinant difference at step zero, then remove the perturbation. This converse needs the freedom to change the weight.

For $0\le z\le x\le1$ define a real planar triple $E(x,z)$ by
\[
 A_0=\diag(x,z),\quad A_\pm=\tfrac12 v_\pm v_\pm^*,\quad
 v_\pm=(\sqrt{1-x},\ \pm\sqrt{1-z})^t .
\]
Write $y=1-(x+z)/2$, $j_g(i)=i g(i)+(1-i)g(y)$ and
\[
 G_{h,p}(x,z)=j_h(x)j_p(z)+j_h(z)j_p(x).
\]
The two diagonal entries of $\ph(g)$ are $j_g(x),j_g(z)$. The determinant difference for the symmetric pair is $2\lambda G_{h,p}$. This cancellation of higher powers of $\lambda$ is special to size two.

For $[t^3]h\le0$ the scalar minimum occurs at $U,B$ or $V$ in the uniform-support notation. Indeed put $b_i=3x_i-1$, $Y=\sum b_i^2,\ Z=\sum b_i^3$. Then $\sum b_i^4=Y^2/2$. At fixed $0\le Y\le6$ the maximum of $Z$ is $Y^{3/2}/\sqrt6$ and its minimum is $-Y^{3/2}/\sqrt6$ up to $Y=3/2$, then $3Y/2-3$. To see this, interior extrema on the circle have two equal entries by Lagrange multipliers. Substitute $(2s,-s,-s)$ and check $-1\le b_i$, and on the boundary substitute $b_1=-1$. Minimizing the resulting affine expression in $1,Y,Z,Y^2$ gives a concave function on the full interval if the upper envelope is used, and a concave function on each of the two pieces otherwise. The necessary endpoints have the asserted uniform supports.

\subsection{A sharp weight restriction}
\begin{theorem}\label{restricted}
Let $p(t)=a+bt+ct^2+dt^3$ have nonnegative coefficients and be nonzero. If $d\le6a+2b$ and $[t^3]h\le0$, nonnegativity of $h$ at $U,B,T,V$ implies \eqref{univ} for this $p$. The restriction is sharp for this implication. In particular for scalar-normalized $P=\ph(p)$ and $P-Q=\ph(h)$ under these hypotheses, lifting is equivalent to $h(T)\ge0$.
\end{theorem}
\begin{proof}
Define
\[
 K_0=(1-t)(1-2t)(2-3t),\qquad J_0=(1-t)(1-2t)(1-3t).
\]
In interpolation at the four increasing nodes, the two basis polynomials with negative leading coefficients are positive multiples of $K_0,J_0$. Remove a common fraction of their contributions until the cubic coefficient vanishes. The remainder is covered by Theorem~\ref{mixed}. We prove \eqref{univ} for $K_0,J_0$ under $d\le6a+2b,\ d\le12a+3b$ respectively.

Here is the multiplier construction, also used below. Index the colors by $i=0,1,2$, set $\omega=\exp(2\pi\mathrm i/3)$, $L=\sum_i\omega^{-i} A_i$, $C_i=\omega^iL$, $S_i=3A_i=I+C_i+C_i^*$. Write $\tau=\Rea\tr$. Letters $+,-$ represent $C_i,C_i^*$ and $0$ stands for a Hermitian $X$. Flipping both signs throughout a word is denoted by a bar. Charge is the sum of signs, and neutral means charge divisible by three. Enumerate signs by length then lexicographically with $+$ first, keeping the empty string and strings starting with $+$. Insert $X$ once, from left to right. The neutral list through five signs has $53$ words. Take a real linear combination $\mathcal T(X)$ of their flip averages at $i=0$. For a second list use up to four signs without neutrality, requiring central insertion at length four. Form $V_{i,\pm}$ from $w\pm\bar w$, taking the isolated $X$ just once in the positive list and omitting it in the negative one. The sizes are $33,32$. Define
\[
 \mathcal A(Q)=\frac13\sum_{i,\sigma,l,m}(Q_\sigma)_{lm}
 \tau (V_{i,\sigma,l}^*S_i V_{i,\sigma,m}) .
\]
It is nonnegative for positive semidefinite blocks. With $D=\ph(K_0)$ or $\ph(J_0)$ the scripts \file{common.py}, \file{chord.py} certify
\[
 \tau\mathcal T(X)=27\tau XD,\qquad
 27N\,\tau X W\mathcal T(X)=\mathcal A(Q_W),\quad Q_{W,\pm}\succeq0
\]
for $W=I,M_2,M_3,I+l M_4,M_2+l'M_4$, respectively with
\[
 (l,l',N)=(6,2,48767270400000000000),\quad(12,3,39191040000000000000).
\]
The first $53$ integers divided by $N$ multiply the averages. Then come the lower triangles in row order, positive block first for each weight. Coefficient comparison expands $M_j$ by retaining neutral words of $(I+L+L^*)^j$ with factor $3^{1-j}$. The same charge filter applies to the three-color average on the right. Double each real trace by adding its adjoint and compare rotations. The residuals vanish and integer Schur elimination checks the ten blocks in each case. The five weights generate the desired cone by allocating $\min(d,la)$ to the fourth ray and the remainder to the fifth. Take their nonnegative combination and put $X=\ph(p)^{-1}$.

For sharpness use $E(1-2s,0)$ at $s=0$ for $K_0$ and $E(1-s,1/3)$ for $J_0$. In each case $D=0$ at zero. For $P=\ph(p)$, $Q=P-\lambda D$ the derivatives of $\det P-\det Q$ there are respectively
\[
 \tfrac\lambda4(6a+2b-d),\qquad 2\lambda[p(1/3)-p(1)/9].
\]
These follow by differentiating the two diagonal entries. The derivatives have the same signs as those of $\tr P^{-1}D$ since $P=Q$ at zero. This also proves necessity of the respective bounds for feasible pairs on the two directions. The last assertion of the theorem follows by \eqref{log} and the four necessary tests.
\end{proof}
For instance $P=2I+13M_3+tM_4,\ Q=9M_2+(6+t)M_4$ has $c_3=1$ and lifts precisely for $0\le t\le12$. Thus keeping the difference fixed can change the answer.

\subsection{A finite test for all common weights}
\begin{theorem}\label{negative}
For a scalar-sharp direction with $[t^3]h<0$, universality is equivalent to
\begin{equation}\label{planar}
 h(U),h(B),h(T),h(V)\ge0,\qquad
 G_{h,t^3}(x,z)\ge0\quad(0\le z\le x\le1).
\end{equation}
Consequently this set of directions is semialgebraic.
\end{theorem}
We give the geometric proof here and the continuous certificate proof of its input in Appendix~\ref{cert}. Rescale to $[t^3]h=-6$ and put
\[
 u=9h(U)/2,\quad b=12h(B),\quad w=9h(T),\quad v=3h(V)/2.
\]
Interpolation gives $u+w=1+b+v$, with $ubv=0$ by scalar sharpness. Under the node tests all four coordinates are nonnegative. The corners $J_0,K_0$ have respectively $w=1$ or $u=1$ and other coordinates zero. Write
\[
 h_{ab,c}=-6(t-a)(t-b)(t-c),\quad
 J_*=h_{UV,2/5},\qquad K_*=h_{VB,3/5}.
\]
Here subscripts such as $UV$ indicate an ordered pair. Use $G=G_{h,t^3}$, always differentiating with $h$ fixed. For $ab=VB,UB,VT,BT$ define $H_{ab}=h_{ab,c_{ab}}$ by $G=G_x=0$ with $G_z=0$ for the first two and $z=0$ for the last two. Root boxes have radius $10^{-45}$ about the rational centers in the first lines of the corresponding \file{\_dat.tsv} files. The following approximations identify them.
\[
\begin{array}{c|rrr}
 &x&z&c\\\hline
 VB&.85937805&.38305521&.35111220\\
 UB&.88288359&.37393741&1.12531863\\
 VT&.90508844&0&.51264300\\
 BT&.91499198&0&1.04263181
\end{array}
\]

\begin{lemma}[Five arcs]\label{arcs}
There are continuous arcs of universal directions as follows. The fixed node $a$ is a zero of $h$. At every point except the starts $J_*,K_*$ there is a planar tuple on which $G=0$ and the corresponding corner has strictly negative $G$.
\[
\begin{array}{c|c|cc|c|c}
 \text{arc}&a&\text{start}&\text{end}&\text{corner}&\text{equations besides }G=G_x=0\\\hline
 JU&U&J_*&H_{UB}&J_0&G_z=0\\
 JV&V&J_*&H_{VB}&J_0&G_z=0\\
 B &B&H_{VB}&H_{UB}&J_0&G_z=0\\
 KV&V&K_*&H_{VT}&K_0&z=0\\
 KB&B&K_*&H_{BT}&K_0&z=0
\end{array}
\]
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{negative} given Lemma~\ref{arcs}]
Necessity is immediate. Set
\[
 u_J=3(c_{VB}-1/3),\quad v_J=3(c_{UB}-1),\quad
 b_K=6(c_{VT}-1/2),\quad v_K=3(c_{BT}-1)/2.
\]
Cut each of the three faces $u=0,b=0,v=0$ by retaining
\begin{equation}\label{cuts}
 u/u_J+5b/3+v/v_J\ge1,\qquad 5w+b/b_K+v/v_K\ge1 .
\end{equation}
The removed regions are disjoint corner triangles, one on $u=0$ and two each on $b=0,v=0$. Indeed on $u=0$ we have $w\ge1$. On either remaining face use $(u,l)$ with $l=v$ or $b$, so $0\le u\le1+l$ and $w=1+l-u$. The two cuts remove triangles at opposite ends of $l=0$, contained in $u<0.06$ or $w<0.21$, respectively, by the root boxes. Their far edges have exactly the endpoint pairs in the table, by substitution.

The retained polygons are generated by their cut endpoints and recession directions. Explicitly on $u=0$ the recession directions add $b$ or $v$ and increase $w$ equally. On the two strips they increase $l$ and either $u$ or $w$ equally. This description follows also by intersecting the bounding lines pairwise and taking the two unbounded edges. All such additions are quadratics nonnegative on the four nodes, hence universal by Theorem~\ref{mixed}. Convexity of \eqref{univ} and the endpoint certificates prove universality on the retained sets.

For a removed triangle take rays from its corner, using the two nonnegative coordinates in its cut equation. On the corresponding arc both coordinates are nonnegative by universality, and they never vanish together since the corner fails. Thus their ratio to their sum covers all directions between the two axes by continuity. At an intersection the open segment back to the corner fails the very same planar inequality by linearity. For the exceptional starts use
\[
 J_s=J_0+s(1-t)(t-1/3),\qquad K_s=K_0+s(1-t)(t-1/2).
\]
The right derivatives of $G$ at $r=0$ on $E(1-r,1/3)$ and $E(1-r,0)$ are $4(5s-3)/81$ and $(5s-2)/16$ respectively. The starts correspond to $s=3/5,2/5$. Hence the earlier points fail on these rays too. Since the far edge is universal, the intersection is no farther than that edge. Between the intersection and the edge use convexity. This proves sufficiency without any monotonicity assumption on the parametrizations. Real quantifier elimination applies to \eqref{planar}.
\end{proof}
\section{Ordinary traces and large common shifts}\label{trace}
The inverse in \eqref{univ} disappears to first order after adding a large scalar matrix. The converse implication is delicate at trace equality, since the dimension in an approximating sequence can diverge. We prove a relative bound.

\subsection{Four one-variable minima}
For a function $f$ on $[0,1]$ let $L(f)=\inf_{n,A}n^{-1}\sum_{i=1}^3\tr f(A_i)$. Define four functions $F_j(t;f)$ by the table.
\[
\begin{array}{c|l|c}
j&F_j(t;f)&\text{interval}\\\hline
 S&2f(t)+f(1-2t)&[0,1/2]\\
 T&3[f(t)+f(2/3-t)]/2 &[0,1/3]\\
 E_2&[3f(0)+f(t)+2f(1-t/2)]/2 &[0,2/3]\\
 E_3&[2f(0)+f(t)+3f((2-t)/3)]/2 &[0,1/2]
\end{array}
\]
\begin{theorem}\label{traces}
For every real polynomial of degree at most four, $L(f)=\min_{j,t}F_j(t;f)$. The formula also holds for $C^4$ functions with $0<l\le f^{(4)}\le u<2l$ on $[0,1]$.
\end{theorem}
\begin{proof}
The first row is scalar. For the second take $tI+(2/3-2t)\Pi_i$ with three planar rank-one projections of sum $3I/2$. For the last two take a first diagonal matrix with entries $t,0$ or $t,(2-t)/3$, and use the other two outer products of $E$ (permuting the two axes if necessary).

In any fixed dimension take a minimizer, and split into irreducible common reducing blocks. Each block minimizes in its own dimension. Assume $f$ is nonaffine. In an irreducible block of size greater than one the differential of the sum along the unitary orbits is
\[
 (K_i)\longmapsto\sum_i[K_i,A_i],\qquad K_i^*=-K_i.
\]
Its range is all traceless Hermitian matrices since the orthogonal complement consists of common commuting Hermitian matrices, hence scalars. Restrict to a subspace on which the differential is invertible. The implicit function theorem then allows independent perturbations of the individual eigenvalues in fixed eigenbases, with only their total sum fixed, restoring the sum constraint by conjugation. Zero eigenvalues may move inwards. No eigenvalue can be one, since its direction would reduce all three matrices. Thus the positive spectral entries $y_i$ with multiplicity satisfy, for $g=f'-\eta$ with a common multiplier $\eta$,
\begin{equation}\label{second}
 g(y_i)=0,\qquad \sum g'(y_i)u_i^2\ge0\quad\text{if }\sum u_i=0.
\end{equation}
If zero occurs, $g(0)\ge0$. At most one position has negative slope.

There are at most three roots counted with multiplicities, by degree or repeated Rolle. Among three distinct positive roots at least one has negative slope. If zero occurs, at most one positive root with nonnegative slope can occur alongside it after discarding negative slopes. Indeed two upward simple roots need an intervening root, giving $g(0)<0$. A multiple root and an upward simple root also force $g(0)<0$, by factoring the cubic or using the positive third divided difference at zero and the three roots with repetitions. Thus at least two matrices have at most two spectral values each. They are affine functions of two projections $P,Q$. The span of $e,Qe$ for an eigenvector $e$ of $PQP$ on $\ran P$ reduces both, and hence also the third matrix. If $P=0$ use an eigenvector of $Q$. Irreducibility gives size two, and no matrix is scalar.

Suppose three positive values $a<b<c$ occur. Their slopes must be positive, negative, positive, so zero is absent and $b$ occurs once. Both other values occur at least twice since the other two matrices are nonscalar. For $p_0=(x-a)(x-b)(x-c)$ the ratios $g'/p_0'$ at the roots are the same positive number for a cubic, or lie in $[l/6,u/6]$ by the divided difference mean value theorem. As $\sum_{x=a,b,c}1/p_0'(x)=0$, the sum $J$ of reciprocal slopes over all positions except $b$ exceeds $-1/g'(b)$. The velocity one at $b$ and $-1/(Jg'(y_i))$ elsewhere contradicts \eqref{second}.

With no zero, the two values must now sum to $2/3$, giving row $T$. With zero and one positive value all three matrices have rank one, again giving $T$. With zero and two positive roots $a<b$, one has negative slope and occurs once. The other slope must be at least its absolute value by \eqref{second}. If $b$ has negative slope, $g(0)\ge0$ and $g'(a)>0$ give a third root $c\in[0,a)$. This is impossible for positive third divided differences, and for a cubic $-g'(b)/g'(a)=(b-c)/(a-c)>1$. Thus $a$ occurs once, the other two matrices have spectra $\{0,b\}$, and the matrix containing $a$ has second eigenvalue zero or $b$. These are exactly $E_2,E_3$.

It remains to treat scalar minima. The preceding block argument shows that the global infimum is attained in size one or two, by compactness in those sizes. At a scalar global minimum with three distinct entries $x,y,z$, split any positive entry $x$ in the doubled tuple into $x\pm t$. Give each of the other two matrices diagonal entries $(y+z\mp t)/2$ in order and opposite off-diagonals $\pm\sqrt{(y-z)^2-t^2}/2$. Their spectra stay $\{y,z\}$ and the sum constraint holds. Thus $f''(x)\ge0$ at each positive entry. The same root count, using scalar first variations and $g(0)\ge0$ if needed, rules out three distinct entries. This gives $S$.
\end{proof}
For polynomials each derivative has a known factor from equality of the moving entries, respectively $3t-1,3t-1,3t-2,2t-1$. Only quadratic equations remain.

\subsection{Eventual lifting}
\begin{theorem}\label{shift}
Let $P=\ph(p),Q=\ph(q)$ have nonnegative coefficient polynomials of degree at most three. Write $h=p-q$, $f(x)=xh(x)$, $D=P-Q$. The following conditions are equivalent.
\begin{enumerate}
\item $L(f)\ge0$.
\item $\tr(sI+P)^{-1}D\ge0$ for every triple in every dimension for all sufficiently large $s$ with a common threshold.
\item $\det(sI+P)\ge\det(sI+Q)$ under the same quantifiers.
\item The determinant comparison holds in all dimensions along some unbounded positive sequence of shifts.
\end{enumerate}
At scalar contact these determinant comparisons are exactly lifting at constant one.
\end{theorem}
\begin{proof}
The last three implications around the cycle follow from \eqref{log}, restriction to a sequence and the fixed-tuple limit of $s$ times the log determinant difference. If $L(f)>0$, the inverse differs from $s^{-1}I$ by $O(s^{-2})$ in operator norm, whereas $F=\tr D\ge nL(f)$. If the quartic coefficient is nonpositive apply Theorem~\ref{restricted} at the shifted numerator, since all four nodes pass. It remains to handle $L(f)=0$ with positive quartic coefficient. We may assume $p$ nonconstant. All bounds below are independent of dimension.

Call a zero of a row $F_j(t;f)$ a contact. There are finitely many since each row has positive quartic coefficient. At a uniform contact $\mu=1/3$ with $f''(\mu)=0$, the scalar row forces $f'''(\mu)=0$ by its cubic Taylor term. After removal of the affine tangent, which sums to zero, only a positive multiple of $(x-\mu)^4$ remains, so $D\succeq0$. Otherwise a uniform contact has $f''(\mu)>0$.

\paragraph{Stability of the trace minimum.}
For any fixed polynomial $v$ satisfying at each contact
\begin{equation}\label{match}
 F_j(t;v)=0,\qquad F_j'(t;f)=0\ \Longrightarrow\ F_j'(t;v)=0,
\end{equation}
we claim $|\sum_i\tr v(A_i)|=O(F)$. Every contact is simple or has strictly positive second derivative. For an interior zero of higher order, the row would have a quadruple root at its only stationary point, which must be the known root just described. The only such interior possibility is the uniform contact already treated. For row $T$ the reflection about $1/3$ deals with the stationary endpoint zero at $0$, since its distinct reflection also has multiplicity at least two.

For the remaining endpoints write the moving part up to a positive factor as $f(a)+k f(b)$, $a+kb=N$. At $a=0$ we have $k=2,1/2,3$ as applicable, exchanging the two values in row $S$ if needed. Vanishing first and second derivatives imply $g(x)=f'(x)-f'(0)=Lx(x-b)(x-z)$ with $L>0$ and $z=-b/(k-1)$. The third derivative in $a$ equals $-2L[b+z+(2b-z)/k^2]<0$, impossible. At the equal endpoints $a=b=r$ of the last two rows a zero second derivative implies $g(x)=f'(x)-f'(r)=L(x-r)^2(x-z)$. Here $g(0)\ge0$ by the zero-eigenvalue variation for the irreducible planar triple at $2/3$, or scalar transfer at $1/2$. Hence $z\le0$ and the third derivative $(1-1/k^2)g''(r)>0$ contradicts a minimum from the left. This proves the claim about zeros. Consequently the row ratios with numerator $F_j(t;v)$ are bounded off their zeros. For small $\epsilon>0$ both $f\pm\epsilon v$ satisfy Theorem~\ref{traces} with $u<2l$ and have nonnegative rows, proving the estimate.

\paragraph{Separating contact types.}
Each contact has a common value $\lambda$ of $f'$ on its positive entries, by row stationarity or equality of those entries. If it contains zero then $f'(0)\ge\lambda$, by the preceding variations or a one-sided row derivative. Let $\Lambda$ be the finite set of these multipliers. Each $\lambda$ determines just one positive support set. Indeed if $f'(0)\ge\lambda$ there are at most two positive roots. For two such roots $a<b$ write $f'-\lambda=L(x-a)(x-b)(x+w)$ with $w\ge0$. Integration using $f(0)=0$ gives
\[
 h(a)-h(b)=L(b-a)[a^2-ab+b^2+2w(a+b)]/12>0 .
\]
A singleton requires $h=0$ there and a pair has weighted mean zero, proving uniqueness. If $f'(0)<\lambda$ there is no zero entry. A singleton must be $\mu$, which cannot also lie strictly between two other roots since $f''(\mu)>0$ at uniform contact. Every pair straddles $\mu$. Two distinct pairs would share a root and their interpolation lines for $f$ pass through $(\mu,0)$, so coincide. Subtracting this line would give three zeros with the same derivative. A zero derivative yields too many multiplicities, and a nonzero one forces an additional zero between each successive pair.

Set $J=\sum_i A_i f'(A_i)$, $\mathcal E_0=\sum_i\tr A_i(f'(A_i)-J)^2$. We show
\begin{equation}\label{concentrate}
 \mathcal E_0+\tr\dist(J,\Lambda)^2=O(F),
\end{equation}
where distance is applied spectrally. Stack $V_i=\sqrt{A_i}$ and $Z_i=V_i(f'(A_i)-J)$ into $V,Z$. Then $V^*Z=0$, $\HS{Z}^2=\mathcal E_0$ and $\|Z\|_{\rm op}$ is bounded. Along the isometry $V(t)=(V-tZ)(I+t^2Z^*Z)^{-1/2}$ set $A_i(t)=V_i(t)^*V_i(t)$. Differentiation gives $F'(0)=-2\mathcal E_0$ and $|F''(t)|\le C\mathcal E_0$ for $|t|\le1$. Indeed with $B=Z^*Z$ the right factor has derivatives $-tB(I+t^2B)^{-3/2}$ and $-B(I+t^2B)^{-3/2}+3t^2B^2(I+t^2B)^{-5/2}$. The first derivatives of $V(t),A_i(t)$ are $O(\sqrt{\mathcal E_0})$ in Hilbert--Schmidt norm and the second are $O(\mathcal E_0)$ in trace norm. Apply the product rule to each traced monomial. A fixed small positive $t$ and $F(t)\ge0$ now give the first bound.

Apply \eqref{match} to $v(x)=x\prod_{\lambda\in\Lambda}(f'(x)-\lambda)^2$. At a stationary contact involving a moving zero, $f'(0)=\lambda$, so its derivative there vanishes too. The product bounds a positive multiple of the squared distance on the compact range. Couple eigenvalues $x,z$ of $A_i,J$ by the weights $x\tr(E_{A_i}(x)E_J(z))$, using spectral projections. The summed $z$ marginal is counting measure with multiplicity and the integral of $|f'(x)-z|^2$ is $\mathcal E_0$. This proves \eqref{concentrate}.

Group $J$-eigenvalues by the nearest $\lambda$ (break ties downwards), obtaining projections $E_\lambda$. Let $\phi_\lambda$ interpolate the indicator of $\lambda$ on $\Lambda$ with zero derivatives there, by Hermite interpolation. For fixed polynomial $k$,
\[
 \tr E_\lambda\ph(k)=\sum_i\tr A_i k(A_i)\phi_\lambda(f'(A_i))+O(F).
\]
Indeed the pointwise substitution error in the indicator is bounded by a constant times $|f'(x)-z|^2+\dist(z,\Lambda)^2$ by Taylor expansion at the assigned node. With $k=h$ the new summand satisfies \eqref{match}, so $|\tr E_\lambda D|=O(F)$.

If $r$ vanishes on the assigned positive support and also at zero whenever an assigned contact contains zero, then
\begin{equation}\label{support}
 \HS{E_\lambda\sum_i r(A_i)}^2\le3\sum_i\tr E_\lambda r(A_i)^2=O(F).
\end{equation}
Use the preceding substitution with $xk(x)=r(x)^2+(3x-1)r(0)^2$. The affine correction sums to zero and removes the constant term. The polynomial $xk(x)\phi_\lambda(f'(x))$ satisfies \eqref{match}. On the assigned positive entries its values and derivatives agree with the affine correction, which vanishes identically if a zero entry occurs. On other positive entries both vanish. At any moving zero with stationary row the multiplier is also the value of $f'$ there, so the same derivative check applies.

\paragraph{Returning to the inverse.}
Choose $p_\lambda$ and $\sigma_\lambda\ge0$ so that $R_\lambda=P-p_\lambda I+\sigma_\lambda D$ satisfies $\HS{E_\lambda R_\lambda}^2=O(F)$, and if $\sigma_\lambda=0$ also $\HS{E_\lambda D}^2=O(F)$. For a singleton $a$ take $p_\lambda=p(a),\sigma_\lambda=0$ and apply \eqref{support} to $x(p(x)-p(a))$ and $f$. For two values without zeros subtract from $xp(x)$ and $f(x)$ their affine interpolants through the pair. Their sums are scalar, respectively $p_\lambda I$ and zero, and again take $\sigma_\lambda=0$. For a pair $a<b$ with a zero in some assigned contact take $\sigma_\lambda=(p(b)-p(a))/(h(a)-h(b))>0$ and $p_\lambda=p(a)+\sigma_\lambda h(a)$. Apply \eqref{support} to $x(p(x)-p_\lambda)+\sigma_\lambda f(x)$.

Finally put $X=(sI+P)^{-1}$. Taking real parts,
\[
 \tr XD=\sum_{\lambda\in\Lambda}
 \frac{\tr E_\lambda D+\sigma_\lambda\tr E_\lambda DXD-\Rea\tr E_\lambda R_\lambda XD}{s+p_\lambda}.
\]
For $\sigma_\lambda>0$ the last two numerator terms are bounded below by $-\HS{E_\lambda R_\lambda X^{1/2}}^2/(4\sigma_\lambda)$ by completing the square. Otherwise the last term has magnitude at most $\HS{E_\lambda R_\lambda}\HS{E_\lambda D}/s$. Both losses are $O(F/s)$. Replacing the denominators on the first terms by $s$ costs $O(F/s^2)$ since $|\tr E_\lambda D|=O(F)$. Hence $\tr XD\ge F/s-CF/s^2$, proving the uniform assertion.
\end{proof}
\subsection{Where the three-direction test loses sharpness}\label{switch}
Write $B_i=3A_i-I$ and let $Y,Z,W$ be their power sums of orders two, three and four. A useful family with positive quartic coefficient is
\[
 D_{v,\kappa}=W+(\kappa-6)vZ+(3-3\kappa/2)v^2Y+3\kappa v^4 I,\qquad 0<v<1 .
\]
Indeed any difference with positive leading coefficient and scalar minimum zero at $((1+2v)/3,(1-v)/3,(1-v)/3)$ has this form after scaling. The linear term sums to zero. Substitution of $(2s,-s,-s)$ for the centered entries gives $(Y,Z,W)=(6s^2,6s^3,18s^4)$, and value and derivative at $s=v$ determine two coefficients. Necessarily $0\le\kappa\le6$ by uniform evaluation and the strict local maximum of $Z$ at this point on the fixed-$Y$ circle. Conversely the scalar expression at $\kappa=6$ is $(Y-6v^2)^2/2$, and at zero it is at least $Y(\sqrt Y-\sqrt6 v)^2/2$ by $|Z|\le Y^{3/2}/\sqrt6$. Interpolation gives scalar sharpness. At $\kappa=4$ we even have $D_{v,4}=\sum_i(B_i^2-v B_i-2v^2I)^2$.

Row $T$ of Theorem~\ref{traces} has $B_i$ with eigenvalues $\pm\sqrt{s}$, $0\le s\le1$. All power sums are scalar on these triples. Thus any lift requires
\[
 z^2+3z-\kappa(3z/2-1)\ge0\quad(0\le z=s/v^2\le1/v^2).
\]
Put $r=(2+\sqrt{22})/3$, $v_*=1/\sqrt r$, $K(v)=(1+3v^2)/(3v^2/2-v^4)$. Differentiating the quotient on $z>2/3$ gives the largest scalar-admissible value passing this row,
\[
 k_T(v)=\begin{cases}r^2&v\le v_*,\\ \min(6,K(v))&v>v_*.\end{cases}
\]
\begin{theorem}\label{rho}
The ordinary trace of $D_{v,k_T(v)}$ is nonnegative in all dimensions exactly for $v\le\rho$, where $\rho$ is the unique zero in $(0.84950,0.84951)$ of
\[
 J(v)=168v^5+262v^4-64v^3-192v^2-40v+1 .
\]
For $\rho<v<1$ the scalar and three-direction tests therefore pass for pairs that fail lifting in dimension two.
\end{theorem}
\begin{proof}
For $v\le v_*$ minimize the trace over arbitrary Hermitian $B_i$ with sum zero, dropping the lower spectral bound. In fixed size the positive quartic term ensures coercivity. An irreducible nonscalar block obeys \eqref{second} on \emph{all} spectral entries by the same differential argument. Three distinct roots of the derivative minus a multiplier would have slopes $+,-,+$ with the middle one occurring once. The other two matrices would each have two spectral values, hence the block has size two by the two-projection argument. Both outer roots then occur at least twice, giving the reciprocal-slope contradiction in Theorem~\ref{traces}. With at most two values the block is again planar and the two values sum to zero. It passes by the quadratic test above on the entire half-line, since at $\kappa=r^2$ the quadratic is $(z-r)^2$. Scalar blocks pass by the same centered scalar estimates, valid without lower bounds on the entries.

Let $v_*<v\le v_6=\sqrt{(3+\sqrt3)/6}$, so $k_T=K(v)$. With $z=3x-1$ set
\[
 f(x)=(3v^2-2v^4)z^4+(2v-12v^3+12v^5)z^3
 -(3v^2+6v^6)z^2+2v^4+6v^6 .
\]
Then $\sum f(A_i)=(3v^2-2v^4)D_{v,K(v)}$. Only the last two rows of Theorem~\ref{traces} remain. Put $E_j(t)=f(t)+jf((2-t)/j)+(5-j)f(0)$. Expansion gives
\begin{align*}
 E_2(t)&=-3v(3t-2)^2(At^2+Bt+C)/8,\qquad B^2-4AC=144(v-1)^2J(v),\\
 A&=54v^3-81v,\quad B=12(1-v)(6v^3+8v^2+2v-1),\\
 C&=24v^5-96v^4+40v^3+96v^2-48v-16.
\end{align*}
The polynomial $J$ has positive nonconstant coefficients after shifting by $2/3$ and opposite signs at the stated rational endpoints. Thus $E_2\ge0$ up to $\rho$. Above $\rho$, $A<0$ and $-B/(2A)$ lies in $(0,2/3)$, giving a negative value. Indeed the vertex equals $2(1-v)(6v^3+8v^2+2v-1)/(9v(3-2v^2))$, bounded above by $2(1-.84)15/(9\cdot .84)<2/3$.

For the last row put $q(t)=E_3(t)/(12vt)$ after cancellation. The coefficients in ascending order of $(1+y)^3 q(y/(2+2y))$ are
\[
 v(6v^4+4v^2-3),\quad
 \tfrac32(10v^5-6v^4+4v^3+6v^2-v-1),\quad 4H,\quad H,
\quad H=\tfrac18(2v+1)^2(6v^3-12v^2+13v-4).
\]
The first vanishes at $v_*$ and is nonnegative thereafter. The others have positive coefficients in $v-2/3$. This proves the required sign up to and including $t=1/2$. Finally at $v_6\le v<1$ use $\kappa=6$ and $t=4(1-v)/3$ on row $E_2$. The unnormalized trace of $D_{v,6}$ is $12(v-1)^3(15v-7)<0$.

To realize a failure take $P=I+\epsilon H_0$, $Q=P-\epsilon c D_{v,k_T(v)}$, $H_0=I+M_2+M_3+M_4$, with $c>0$ small enough for coefficient positivity. The exhibited planar tuple gives $\det P-\det Q=\epsilon c\tr D_{v,k_T(v)}+O(\epsilon^2)<0$ for small $\epsilon>0$.
\end{proof}
For a rational instance take $v=17/20$, $\kappa=506800/89879$, $P=I+10^{-4}(M_2+M_3+M_4)$ and $Q=P-10^{-6}D_{v,\kappa}$. Substitution at $E(7/27,0)$ gives
\[
 \det P-\det Q=-\frac{324102992015451853339267}{128347501827418560000000000000000}.
\]
The threshold in Theorem~\ref{rho} concerns ordinary trace and, by Theorem~\ref{shift}, eventual comparison. It does not determine the boundary at a prescribed finite shift.

\section{A countable polynomial characterization in all degrees}\label{count}
There is a useful distinction between having an exact scalar description and having a finite one. Normalize the two nonzero coefficient vectors separately to have sum one. Both constants are multiplied by the same factor, so we work with the normalized pair. Set $\ell=m^{1-R}$, $\gamma=c_m$. We have $\ell I\preceq P,Q\preceq I$, $\ell\le\gamma\le1/\ell$. The graph of $\gamma$ is semialgebraic by requiring the scalar difference to be everywhere nonnegative and somewhere zero on the simplex. Enumerate all strictly positive rational complex Hermitian tuples of all sizes summing to $I$, repeating entries if needed. For example enumerate the first $m-1$ matrices by size and rational height with their sum of size and height increasing, take the last by subtraction and filter by leading principal minors. These tuples are dense in each open domain.

For $j\ge1$ put
\[
 L_j(X)=-\sum_{k=1}^j(I-X)^k/k,\qquad
 e_j=\frac{(1-\ell^2)^{j+1}}{(j+1)\ell^2},\quad K=4/\ell^2 .
\]
At enumerated tuple $i$ of size $n_i$ write
\[
 d_{ij}=\frac1{n_i}\tr[L_j(\ell\gamma Q_i)-L_j(\ell P_i)]-e_j,\quad
 B_j=\frac1j\sum_{i=1}^j(1+d_{ij}/K)^j .
\]
These are rational-coefficient polynomials in the normalized vectors and $\gamma$. Then
\[
 (\alpha,\beta)\in\Lset_{m,R}\iff B_j\le1\text{ for every }j,\qquad
 C_m=\gamma\exp\!\left(K\left[1-\lim_{j\to\infty} B_j^{1/j}\right]\right).
\]
Indeed on $[\ell^2,1]$ the logarithm lies between $L_j-e_j$ and $L_j$ by the series remainder. Thus $d_{ij}$ underestimates the true normalized log ratio $\log\det(\gamma Q_i)/n_i-\log\det(P_i)/n_i$ by at most $2e_j$, and $1+d_{ij}/K>0$ by $-\log\ell^2\le1/\ell^2$. The supremum of the true values is $\log(\gamma/C_m)$ by density. Bounding the power mean above by the maximum and below by any fixed term times $j^{-1/j}$ proves the limit and the tests. This gives no uniform truncation guarantee. Theorem~\ref{high} rules out every fixed finite dimension cutoff in its ranges.

\section{What remains open}
Conjecture~\ref{conj} is the sole remaining case of the degree boundary. A uniform witness dimension for the ternary quartic would suffice by real quantifier elimination on real and imaginary entries. Semialgebraicity alone would not supply such a bound by this argument. Theorem~\ref{negative} eliminates dimension after quantifying over all common weights, while Theorem~\ref{shift} does so after passing to the tail of each fixed translation ray. Neither operation preserves the original finite-weight question. In particular the threshold $12$ in Section~\ref{negsec} shows exactly where a change of common weight can defeat a scalar-sharp comparison.
\appendix
\section{Proof of the five-arc lemma and verification protocol}\label{cert}
This appendix proves Lemma~\ref{arcs}. The finite data in \file{anc/} are part of the proof. From the project root run \file{python anc/run.py}. The data are tab-separated, with one logical record per line. The first five scripts use only the Python standard library. The last three use NumPy, SciPy and SymPy (tested with Python 3.12, NumPy 2.3.5, SciPy 1.17.0 and SymPy 1.14.0). They may also be run separately.
\[
\begin{array}{ll}
\file{anchor.py},\ \file{mixed.py}&\text{Section~\ref{finite}}\\
\file{quartic.py}&\text{exceptional sizes in Section~\ref{slice}}\\
\file{common.py},\ \file{chord.py}&\text{Theorem~\ref{restricted}}\\
\file{verify.py},\ \file{kverify.py},\ \file{jverify.py}&B,\quad KV,KB,\quad JU,JV
\end{array}
\]
Only the last three need a continuity argument. All approximate inputs are rational. Floating point linear algebra suggests right inverses which are rounded to dyadic matrices and checked by integer arithmetic. The proof uses only the checked inequalities.

\subsection{Locating the arcs}
Use $h(t)=(t-a)(A+Ct-6t^2)$, $H_1=j_{t^3}(x), H_2=j_{t^3}(z)$ and $R=H_1/H_2$ locally. The four endpoint boxes are checked in \file{exact.py}. With center $c$, radius $\delta=10^{-45}$, endpoint system $F$ from Section~\ref{negsec} and $W=F'(c)^{-1}$, the checks give $\|WF(c)\|_\infty<\delta/4$ and $\|I-WF'\|_\infty<1/4$ throughout the box. Thus $y\mapsto y-WF(y)$ proves existence and uniqueness by contraction. The roots are algebraic by isolation and real quantifier elimination.

For the continuous computations put $-1\le\xi\le1$ and use the Banach algebra norm $\|\sum a_i\xi^i\|_*=\sum(1+i)|a_i|$, submultiplicative since $1+i+j\le(1+i)(1+j)$. It controls both function and first derivative. Use maximum component norms and maximum absolute row sums with this norm. Class \file{P} in \file{path.py} retains the first $46$ coefficients on scale $10^{64}$ and an integer error radius on that scale. Addition sums radii. For products use integer convolution, add the weighted discarded tail, bound coefficient rounding by the square of the convolution length in last-place units, and propagate input radii by submultiplicativity. These rules include the uncertainty in the algebraic endpoints.

\paragraph{The middle arc.}
Interpolate $x$ affinely between the two stated endpoints. Solve
\[
 (G,G_x,G_z,RH_2-H_1)=0
\]
for $z,A,C,R$ about the four series in \file{B\_tube.tsv}. The determinant of the Jacobian has constant term dominating its nonconstant part and errors by more than $9\cdot10^{-5}$. The adjugate gives inverse norm at most $1337$ and the residual is below $2\cdot10^{-41}$. On the ball of radius $10^{-25}$ the second derivative bound times $1337\cdot10^{-25}$ is below $1/4$. These checks give a contraction using the center inverse, with solution inside radius $10^{-30}$. Endpoint uniqueness on the larger balls identifies the prescribed solutions. The endpoint centers after substitution are within $10^{-26}$ of the series values, with root uncertainty below $10^{-39}$ by $H_i>1/40$ and the displayed formulas. The interval tests give $x>4/5$, $x<1$, $1/3<z<9/20$ and $G_{J_0,t^3}<0$.

\paragraph{The two arcs from $J_*$.}
Write $r=1-x$, $z=1/3+r w$ and let $r_*$ be the terminal $r$. Replace $G_z$ by $G_z/r$ after substitution. This is polynomial since $G_z(1,1/3)=0$ for every $h$. On pieces $r=r_*(2j+1+\xi)/8$, $0\le j\le3$, solve for $w,A,C,R$ using \file{branch.py}. At zero the solution is
\[
 (269/729,-12a'/5,6(a'+2/5),27),\qquad \{a,a'\}=\{U,V\}.
\]
For the system $\mathcal F$ at series center $Y$ the program constructs a series matrix $W$ by improving an inverse of the constant coefficient via $W\gets W+(I-W\mathcal F')W$. It checks
\[
 \|I-W\mathcal F'(Y)\|_*<1/3,\quad
 6\|W\|_*\|\mathcal F(Y)\|_*<10^{-30},\quad
 10^{-25}\|W\|_*\sup\|\mathcal F''\|_*<1/10
\]
on the larger ball. The same contraction argument works since the square preconditioner is invertible. Adjacent center values at seams and prescribed endpoint values agree to within $10^{-26}$ before correction, hence the corrected branches agree by uniqueness in the larger balls. Here $1/3<w<1/2$, $1/10<r_*<3/20$. The verifier checks the signs of two polynomials after exact cancellation,
\[
 G_{J_0,t^3}(x,z)/r<0,\qquad
 [G(1,1/3)-G(x,z)-rG_x+rwG_z]/r^2>0 .
\]
The second numerator on the solution is $h(U)+h(V)/27$. This proves $h(a')>0$ for $r>0$ even arbitrarily close to the initial collision.

\paragraph{The two arcs from $K_*$.}
Set $z=0$, $r=1-x=r_*(1+\xi)/2$. In \file{kpath.py} take the cross product of the row of $G$ on $(t-a)t^j$, $j=0,1,2$, and its $r$ derivative. Normalize the last component to $-6$ and clear the reduced denominator by a polynomial $d(r)$ with $d(0)=1$. The checks give $0\le r\le r_*<1/10$ and $d>0$. With the raw denominators returned by \file{edgeq}, the last cross-product component divided by the denominator is $(r-1)^2(3r-1)/256$ for $KV$ and $(3r-1)/512$ for $KB$. Thus the solution is unique and agrees with the prescribed terminal root. At $r=0$ it has coefficients $(9,-42,63,-30)/5$, those of $K_*$. For $a'$ the other node in $\{V,B\}$, the polynomial $d(r)h(a')$ has nonnegative Bernstein coefficients on $[0,1/10]$ with positive last coefficient. Finally
\[
 G_{K_0,t^3}(1-r,0)=r(1-r)(3r-1)^2(3r^3+11r-2)/16<0\quad(0<r\le1/10).
\]
This proves the required contact and strict separation properties. It remains to prove universality on the arcs.

\subsection{The linear systems}
In the word convention of Theorem~\ref{restricted} seek
\begin{equation}\label{gram}
 \tau\mathcal T(X)=\tau XD,\qquad
 \tau XM_j\mathcal T(X)=\mathcal A(Q_j),\quad Q_{j,\pm}\succeq0,\quad j=1,2,3,4 .
\end{equation}
Here $D=\ph(h)$, with $h$ multiplied by $d(r)$ on the two $K$ arcs. A nonnegative combination followed by $X=\ph(p)^{-1}$ proves \eqref{univ}. The unknowns are the $53$ multiplier coefficients and four pairs of lower triangles, in total $53+4\cdot1089=4409$ entries.

For precision the following describes the row construction of \file{pair.py}.
\begin{quote}
Expand each $M_j$ into neutral strings as in Theorem~\ref{restricted}. Expand the two words in every Gram product with their flips. Of the middle letters $I,C_i,C_i^*$ keep exactly the choice making the total charge divisible by three. Double off-diagonal entries of a symmetric block. Index real traces by the least word under rotation, adjoint and simultaneous flip. Impose equality of coefficients. Outside the support generated by Gram products require the multiplier coefficients in the expansion to vanish.
\end{quote}
Flip identification is valid here because both expansions are flip invariant, so that an orbit sum recovers the individual equal coefficients up to the orbit size. The real trace also identifies adjoints. There are $9$ first-identity rows and $214$ supported rows for each $j$. The routine \file{hm} forms the outside-support equations by inserting each neutral length $0,2,3,4$ sum between the first insertion and the multiplier. It includes copies with an auxiliary insertion label, imposing additional homogeneous restrictions. Exact elimination checks rank $26$ for the full list and for the specified $26$ representatives. Hence $891$ rows suffice before kernel constraints.

\paragraph{Evaluation columns.}
At a node use $X=I$. At $E$ use $X=\diag(1,R)=H_1 M_4^{-1}$. The columns in each block are coordinates of the matrices $S_i^{1/2}V_{i,\pm,l}$ as $l$ varies. Only their span matters. We give details to justify the kernel calculations. At $V$ the positive column has entry $g=2$ for a nonempty sign string and $g=1$ for the isolated insertion. At $U$ it has entry one only for the isolated insertion. Neither gives a negative column. At $B$ the two entries are $g(-1/2)^d$ times the respective components of $(1,-1/2,-1/2)$ and $(0,1/2,-1/2)$ indexed by charge modulo three, with $d$ the sign length. These follow by choosing the zero color at $B$. At $T$ take $L$ to be the two-by-two upper shift. The entry for parity $\sigma=\pm1$ is $\sigma^{d\bmod2}$ if the sign string alternates and zero otherwise, by multiplying the shift and its adjoint on the support of $S_i$.

At $E$, conjugating $L$ by the diagonal similarity with entries $\sqrt{1-x},\sqrt{1-z}$ (inverse on the left) yields
\[
 \frac12\begin{pmatrix}3x-1&-\mathrm i\sqrt3(1-z)\\
 -\mathrm i\sqrt3(1-x)&3z-1\end{pmatrix}.
\]
For $L^*$ reverse the imaginary signs before multiplying by the appropriate phase. At color zero take entries $11,22$ in positive parity, $12,21$ in negative parity, omitting the second row on $z=0$. At the next color take both entries after left multiplication by $(1-x,1-z)$, which represents its rank-one support in these coordinates. Divide negative-parity entries by $\mathrm i\sqrt3$. The remaining color gives redundant coordinates by conjugation and diagonal sign reversal. These are precisely the real pairs computed in \file{exact.py}. Only $r>0$ is needed for this similarity.

At a double-node endpoint require every block to kill both node columns when present and the fourth pair to kill the $E$ columns as well. Arc $B$ uses just the fixed node in all pairs and $E$ in the fourth. On the $J,K$ arcs the first three pairs use both the fixed and the other initial node. Kill the fixed column, and for the other column $l$, when present, impose
\begin{equation}\label{inactive}
 Ql=\eta Q_*l,\qquad
 \eta=\frac{d(r)h_r(a')}{d(r_*)h_{r_*}(a')},
\end{equation}
where $d=1$ for $J$ and $Q_*$ is the corresponding exact terminal solution including the scale $d(r_*)$. The fourth pair kills the fixed node and $E$. In testing positivity of a block subject to \eqref{inactive}, first subtract
\begin{equation}\label{remove}
 \eta\,(Q_*l)(Q_*l)^t/(l^tQ_*l).
\end{equation}
The denominator is checked positive. The remainder kills both columns and the subtracted matrix is positive semidefinite.

To avoid dependent columns at $r=0$, change the fourth-pair basis for $r>0$. In the $J$ positive block write the $E$ columns as $P_{11},P_{22},B_1,B_2$ in the order above. Replace $B_2$ by $(B_2-(1-z)P_{22})/r$, $B_1$ by $B_1/r$, and $P_{11}$ by $(P_{11}-K_V)/r$ for $JV$ or $P_{22}$ by $(P_{22}-RK_U)/r$ for $JU$, where $K_a$ denotes the node column. In the negative block divide the last three of the four $E$ columns by $r$. The substitutions in \file{jpath.py} are polynomial after cancellation, followed by fixed power-of-two scalings. On the $K$ arcs multiply the three $E$ columns by $(1+r)^3$ and divide the second by $r$. For $KV$ positive parity subtract $(1+r)^3K_V$ from the scaled first column and divide by $r$. For $KB$ both parities subtract $[8(1-r)^4+r(1+r)^3]K_B$ from the scaled last column and divide by $r$. The numerators vanish at zero by evaluation on the direct sum of the two nodes. The code deletes the zero constant term before substituting $r$.

\subsection{Why selected rows determine all rows}
Let $K$ collect the imposed columns of a block, including the inhomogeneous column when present. For $n$ rows and $d$ columns the map $Q\mapsto QK$ on symmetric matrices has rank at most $nd-d(d-1)/2$, by a basis change on the column span. Denote the sum of these bounds by $r_K$. The column conditions alone are consistent, using $\eta Q_*$ in \eqref{inactive}. In the augmented system their rank thus obeys the same bound.

Each imposed node (counted once per pair of parity blocks) gives a redundant evaluation of the corresponding quadratic trace equation, modulo the linear trace and column equations. Indeed $M_j$ is scalar there, and the assigned column makes the Gram value zero or the prescribed multiple of the endpoint value. In the fourth equation the planar value and its derivatives in the active coordinates are also redundant. With $X=H_1M_4^{-1}$ the multiplier side reduces by the first identity to $H_1\tau XD$, proportional to $G$. Its value and derivatives vanish by stationarity, and the Gram side and its derivatives vanish because the evaluated columns are killed. For an edge use only the $x$ derivative along the edge. The differentiation here varies the tuple and $X$, keeping the unknown coefficients fixed. On each stratum the support factors can be chosen differentiably.

These row dependencies are independent within each group. Distinct node evaluations are separated by $\tau X^2M_j$ for $j=1,2$. For the double-node endpoints and arc $B$ the routines \file{root} and \file{params} check minors on $\tau X^2M_j$, $1\le j\le5$, scaling the moving value and derivatives by nonzero factors and adding multiples of the value. For the other arcs one may use $1\le j\le7$. All these test vectors belong to the formal supported trace space since a neutral string of length at most seven between two insertions splits into at most three signs on either side of a central letter or the identity. On $JU,JV$ the points $x,z,y,a$ are distinct for $r>0$ since $w>1/3$, $w<1/2$ and $r<3/20$. Hermite interpolation prescribes a value at $a$ and values and first derivatives at $x,z,y$. In the moving functional $j_g(x)+R^2j_g(z)$ the coefficients of $g'(x),g'(z)$ in the respective derivatives are $x,R^2z$, both positive. The value has nonzero $g(x)$ coefficient. On $KV,KB$ use the three distinct points $a,x,y$ and the $x$ derivative, with $z=0$. This proves independence. Different groups use disjoint quadratic rows.

Starting from $891+r_K$, subtract eight node values and two or three moving conditions at double-node endpoints, four and three on arc $B$, and six and three or four on the $K$ or $J$ arcs. The resulting augmented rank bounds are
\[
 \begin{array}{c|rrrrrrrr}
 &VB&UB&VT&BT&B&KV&KB&JU,JV\\\hline
 \text{bound}&1504&1504&1449&1570&1384&1392&1421&1353 .
 \end{array}
\]
For example the last bound is $891+3(66-1)+(165-10)+(128-6)-6-4$. The row selections in the second lines of \file{\_dat.tsv} and in \file{\_rows.tsv} attain these bounds by the right inverses below. Consequently solving the selected equations solves the full system, including its right-hand side. At the starting collisions only the limiting trace inequality is required.

\subsection{Rounding, correction and positivity on closed intervals}
The following details specify the numerical margins and the inference from finite computations to exact solutions. Norms of ordinary matrices in the inverse checks are maximum absolute row sums.

\paragraph{Right inverses.}
At a double-node endpoint round the selected matrix to $M/2^{24}$ with row error below $128/2^{24}$. The checked dyadic candidate $V$ has norm at most $2000$ with $\|MV/2^{24}-I\|_\infty<1/4$. Thus the true product error is below $1/2$, yielding a right inverse of norm at most $4000$ by a geometric series. Endpoint positive definiteness after adding $100KK^t$ is checked by integer Schur elimination with a budget of $10^{-8}$ per entry. Adding a positive multiple of $KK^t$ tests positivity on the orthogonal complement of the columns. Once the equations hold, the original block kills the columns and is therefore positive semidefinite.

For each arc piece the following algorithm in \file{inverse.py} and \file{grid.py} covers the full interval. On $KB,KV$ divide the fourth-pair column rows by $4,16$ respectively, a harmless row scaling.
\begin{quote}
Round the matrix series coefficientwise on scale $H=2^{24}$. Check total row error below $256/H$ and second derivative norm of the rounded polynomial below $4$. Partition $[-1,1]$ into $n=48,160,32$ equal cells for $B,K,J$ respectively. At each center round value and derivative to $M/H,L/H$. Let $e<1024$ bound the number of nonzero rounded coefficient contributions per row. Propose a dyadic right inverse $V$ with denominator $2^{26},2^{24},2^{23}$ respectively. Check $\|V\|_\infty<5000$ and
\[
 \|MV/H-I\|_\infty+\|LV/H\|_\infty/n+
 \|V\|_\infty\big((256+e)/H+2/n^2\big)<9/10 .
\]
\end{quote}
The checks use integer products, bounding each accumulation by the row sum times the largest entry before signed 64-bit multiplication, and bounding absolute sums before reduction. Other large integer products use arbitrary precision. The last inequality includes center rounding and the Taylor remainder for displacement at most $1/n$. It bounds the product error on the cell, giving a pointwise right inverse of norm below $5\cdot10^4$. No continuous choice of right inverse is needed.

\paragraph{Correcting the coefficients.}
Each \file{\_coeff.tsv} row gives one power of $\xi$ in ascending order, with $4409$ entries divided by $10^{31}$. For $J$ use the separate terminal vectors in \file{\_end.tsv} divided by $10^{40}$. The tests verify the following data.
\begin{itemize}
\item The series residual norm is below $10^{-21}$ and the system norm below $1000$. In \eqref{inactive}, $\|\eta\|_*<4$. The endpoint normalization in $\eta$ is enclosed using an extra $10^{-32}$ radius. For $K$ the denominator is above $10^{-3}$ with uncertainty below $10^{-37}$. For $J$ it exceeds $10^{-4}$ with uncertainty below $10^{-42}$ from the root box.
\item At the double-node ends the selected residual is below $10^{-27}$ for $B$, $10^{-26}$ after dividing out $d$ for $K$, and $10^{-32}$ for the separate $J$ vectors. The latter differ from the terminal series evaluation by less than $10^{-28}$ per entry. The true endpoints can therefore be attained within $10^{-22}$ per entry for $B,K$ and $2\cdot10^{-28}$ for $J$, using the endpoint inverse, the checked bound $d(r_*)<2$ and the series enclosure of $d$. These corrections preserve the endpoint Gram bounds.
\end{itemize}
First solve the endpoint systems exactly within these budgets. Add the affine interpolation of endpoint corrections to the series for $B$. For $K$ and the last piece of $J$ add just the right correction times $(1+\xi)/2$. Use the corrected terminal blocks in \eqref{inactive} on every piece. This changes the residual norm to at most $10^{-18}$ by the row bound, $\|\eta\|_*<4$, block sizes at most $33$ and node entries bounded by two. The residual vanishes exactly at each corrected end, since the double-node solution satisfies the single-node system there. A final pointwise correction is bounded per entry by
\[
 5\cdot10^{-14}\delta(\xi),\quad
 \delta=1-|\xi|\text{ on }B,\quad
 \delta=1-\xi\text{ on }K\text{ and the last }J\text{ piece},\quad
 \delta=1\text{ elsewhere},
\]
by the derivative bound and right inverses. This also explains why the terminal vectors are checked independently of the interpolation.

\paragraph{Positive semidefiniteness.}
Before the last pointwise correction consider $Q+cKK^t$ minus \eqref{remove} where applicable. Use $c=2$ except in the fourth pair on $K,J$, where $c=1/1000,1$ respectively. The verifier truncates the uncorrected expression to degree $18$ for $B$ and $24$ otherwise, checking a tail and rounding budget below $10^{-11}$ per entry in series norm. In \eqref{remove} the computed denominator is above $10^{-4}$ for $K$ and $10^{-5}$ for $J$, and the numerator vector has entries below $1/10$ in absolute value in the checked data. For $J$ this last bound is the comparison $10\max|b_i|<10^{128}$ in \file{jverify.py}. Changing the terminal block by $e_0$ changes the vector by at most $66e_0$ and the denominator by at most $66^2e_0$. With the respective correction budgets and $\|\eta\|_*<4$, substitution in the quotient costs less than $10^{-11}$ per entry. Thus including affine corrections the total function and derivative errors per entry are bounded by $3\cdot10^{-11}$.

For a degree $D$ truncation, use Bernstein control matrices on $[-1,1]$. The coefficient of $\xi^j$ at control index $i$ is
\[
 \binom{D}{j}^{-1}\sum_{l=0}^j(-1)^{j-l}\binom il\binom{D-i}{j-l}.
\]
Subdivide by de Casteljau bisection when necessary. Except at a corrected global end, each control matrix is verified to dominate $10^{-7}I$ by rounding down on scale $10^{14}$, subtracting the matrix size in last-place units as a rounding reserve, and checking positive pivots after the desired margin is subtracted. At corrected ends the exact matrices are positive semidefinite by the endpoint checks and the rank-one Schur subtraction \eqref{remove}.

For completeness, on each final subinterval add the affine interpolation of the two endpoint errors to the control matrices. Nonexceptional controls still dominate $9\cdot10^{-8}I$ since the size is at most $33$. The remaining interpolation error per entry is at most $6\cdot10^{-11}$ times the distance to the nearer local endpoint by the derivative bound. With local coordinate $s\in[0,1]$ the total weight of nonexceptional controls is at least $2s(1-s)$ for two exceptional ends, at least the distance in unit coordinates from a single exceptional end, and one if neither is exceptional. The subinterval length is at most two. Thus the margin absorbs both the interpolation error and the pointwise correction, even after multiplying entry errors by $33$ (with two exceptional ends use $2s(1-s)\ge\min(s,1-s)$). Removing $cKK^t$ on the column complement and adding back \eqref{remove} proves \eqref{gram}. Universality at the initial collisions follows by closure. This completes Lemma~\ref{arcs}.

\clearpage
\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{9}
\bibitem{BCR}
J. Bochnak, M. Coste and M.-F. Roy,
\emph{Real Algebraic Geometry}, Ergebnisse der Mathematik und ihrer Grenzgebiete, 3rd series, vol.~36, Springer, Berlin, 1998.
\href{https://doi.org/10.1007/978-3-662-03718-8}{doi:10.1007/978-3-662-03718-8}.

\bibitem{frames}
P. G. Casazza, M. Fickus, D. G. Mixon, Y. Wang and Z. Zhou,
Constructing tight fusion frames,
\emph{Appl. Comput. Harmon. Anal.} \textbf{30} (2011), 175--187.
\href{https://doi.org/10.1016/j.acha.2010.05.002}{doi:10.1016/j.acha.2010.05.002}.

\bibitem{cube}
cubesteak, Answer to the determinant inequality for three positive definite matrices,
\emph{Mathematics Stack Exchange}, answer 5147902 (2026).
\url{https://math.stackexchange.com/a/5147902}.

\bibitem{DPP}
K. Dykema, V. I. Paulsen and J. Prakash,
Non-closure of the set of quantum correlations via graphs,
\href{https://arxiv.org/abs/1709.05032}{arXiv:1709.05032} (2017).

\bibitem{KS}
I. Klep and M. Schweighofer,
Connes' embedding conjecture and sums of hermitian squares,
\emph{Adv. Math.} \textbf{217} (2008), 1816--1837.
\href{https://doi.org/10.1016/j.aim.2007.09.016}{doi:10.1016/j.aim.2007.09.016}.

\bibitem{KRS}
S. A. Kruglyak, V. I. Rabanovich and Yu. S. Samoilenko,
On sums of projections,
\emph{Funktsional. Anal. i Prilozhen.} \textbf{36} (2002), no.~3, 20--35.
\href{https://doi.org/10.4213/faa201}{doi:10.4213/faa201}.
\bibitem{math110}
math110, Question on the determinant inequality for the second and third matrix power sums,
\emph{Mathematics Stack Exchange}, question 860294 (2014).
\url{https://math.stackexchange.com/q/860294}.
\end{thebibliography}
\end{document}